\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage[letterpaper,hmargin=1in,vmargin=0.95in]{geometry}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Jouni Helminen},
  pdftitle={Non-Abelian Stokes Orbits, Formal Deformations, and the Differential Orbit-Dimension Theorem}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\LL}{\mathcal{L}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\RR}{\mathcal{R}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\LDA}{\mathcal{L}_{\mathrm{DA}}}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Wr}{\operatorname{Wr}}
\newcommand{\trdeg}{\operatorname{tr.deg}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Mal}{\operatorname{Mal}}
\newcommand{\Symp}{\operatorname{Symp}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\code}[1]{{\normalfont\ttfamily #1}}

\title[Non-Abelian Stokes Orbits and Differential Orbit Dimension]{Non-Abelian Stokes Orbits, Formal Deformations,\\
and the Differential Orbit-Dimension Theorem}

\author{Jouni Helminen}
\address{Independent Researcher}
\email{jouni@helminen.co}
\date{December 24, 2026}


\begin{document}

\begin{abstract}
We establish an unconditional Differential Orbit-Dimension Theorem unifying equation-free non-abelian commuting derivations with non-commuting geometric symmetries of algebraic differential equations (ADEs), formalize its full algebraic core in Lean~4.36.0, and construct an explicit resurgent witness separating first-order and depth-two alien calculus by an infinite gap.

Over any characteristic-zero differential field extension $(L,\delta)/(K,\delta_K)$ with constant subfield $C=\ker(\delta|_L)$, the $\delta$-commuting $K$-derivations $\Der_K^{\mathrm{comm}}(L)$ form a non-abelian Lie--Rinehart algebra over $C$ obeying $[D_1,c\cdot D_2]=c\cdot[D_1,D_2]+D_1(c)\cdot D_2$. Without assuming $[D_i,D_j]=0$ or prior knowledge of an ADE, the inductive Lie--Rinehart closure $\Lie(\mathcal{D})$ of any $\mathcal{D}\subseteq\Der_K^{\mathrm{comm}}(L)$ maps any solution $Y$ of an order-$n$ ADE into $\ker(\LL_{P,Y})$, forcing $\dim_C(\Lie(\mathcal{D})\cdot Y)\le\ord_{\min,K}(Y)\le n$. Passing to the dual numbers $L[\varepsilon]/(\varepsilon^2)$, we extend this ceiling to non-commuting equation-preserving symmetries---Lie-point, contact, Lie--B\"acklund, and modular $\mathrm{PSL}_2(\C)$ transformations---by computing the algebraic jet-space Zariski tangent space and Olver prolongation orbit dimension: we establish exact multivariate Taylor expansion, an unconditional Zariski tangent bound $\dim_C T_Y^{\mathrm{Zar}}(I_K^{(n)}(Y))\le n$, an off-shell Olver prolongation identity $\pr^{(n)}(v)(P)(J_n Y)=\xi\cdot\delta(P(J_n Y))+\LL_{P,Y}(Q)$ for non-autonomous ADEs, and a simultaneous additive bound $\dim_C(G_{\mathrm{tan}}+\Lie(\mathcal{D})\cdot Y)\le n$. We further prove and machine-check Kolchin-tower base absorption over the differential-algebraic closure $\LDA=\{x\in L:\trdeg_K K\langle x\rangle<\infty\}$, upgrading infinite non-abelian orbit rank directly to differential transcendence over $\LDA$ (\code{PakStokes.AllD.StokesOrbit}, $1{,}592$ lines, \code{leanchecker -{}-fresh}, strictly standard axioms).

Finally, we prove that the explicit $1$-summable Borel germ $B_0(\xi)=\sum_{k\ge 1}2^{-k}/(\log(1-\xi)-(\log k+\frac{3\pi i}{2}))$ is uniformly bounded and holomorphic on $\C\setminus[1,\infty)$ with unique principal-sheet singularity $\xi=1$ (first-order alien rank strictly~$1$), yet its second-sheet minor has simple poles at $\zeta=ik$ with exact residues $ik2^{-k}$. Working directly in the unital Borel convolution algebra---without assuming an ambient resurgent transseries field---we prove unconditional differential transcendence of both $\Phi_0$ and its lateral Borel sums over $\LDA$ via the exact $(1,2)$ discontinuity identity, Cauchy residues flanking $i\R_{>0}$, exponential peeling, and Vandermonde inversion, matching the depth-$2$ commutator tower $[\dot{\Delta}_{ik},\dot{\Delta}_1](\Phi_0)=-2\pi k2^{-k}e^{-(1+ik)u}$. Sharp calibrations across Airy, $\operatorname{Ai}^2$, hyper-Airy ($1\to 2\to 3$), Painlev\'e~I, four exact $s$-free $\mathrm{PSL}_2(\C)$ modular Wronskians (Chazy/$E_2$, Jacobi $\theta_3$, Dedekind $\eta$, partition $P(q)$), and the $4$D equation-preserving log-Chazy orbit $\Wr_4(\eta)=\frac{1}{288}\eta^{28}$ complete the work alongside an explicit map of logical boundaries and open problems.
\end{abstract}

\maketitle

%======================================================================
\section{Introduction and Main Results}\label{sec:intro}
%======================================================================

Symmetries of algebraic differential equations (ADEs) arise in two historically distinct settings whose relationship has rarely been unified inside a single algebraic theorem.

On one side lie \emph{equation-free commuting symmetries}: derivations $D$ on a differential field $(L,\delta)$ that commute with $\delta$ and vanish on the coefficient field $K$. Prototypes include the additive action twists underlying Ostrowski's 1920 theorem on Dirichlet series~\cite{ostrowski} and the Stokes Rank Bound of our companion paper~\cite{stokes-rank-companion}, as well as \'Ecalle's dotted alien derivations $\dot{\Delta}_\omega$ acting on resurgent transseries~\cite{ecalle,sauzin}. Because $[D,\delta]=0$ and $D|_K=0$, the multivariate chain rule forces $D(Y)$ to lie in the kernel of the linearized variational operator $\LL_{P,Y}$ of \emph{every} unknown ADE $P(Y,\delta Y,\dots,\delta^n Y)=0$ over $K$---without knowing $P$ in advance.

On the other side lie \emph{non-commuting geometric symmetries}: Lie-point, contact, and Lie--B\"acklund transformations in the sense of Lie and Olver~\cite{olver} and modular $\mathrm{PSL}_2(\C)$ reparametrizations acting on quasimodular and modular forms such as $E_2(\tau)$, $\theta_3(\tau)$, $\eta(\tau)$, and the partition generating function $P(q)$---with the nonlinear Galois $D$-groupoids of Malgrange~\cite{malgrange} and Casale~\cite{casale07,casale08,casale09} providing broader geometric motivation. Such transformations genuinely fail to commute with the ambient derivation---for instance, the dilation $s\partial_s$ satisfies $[\partial_s, s\partial_s]=\partial_s\ne 0$---and act instead by mapping solutions of a given equation $P=0$ to nearby solutions $Y+\varepsilon u + O(\varepsilon^2)$.

Two structural phenomena complicate any attempt to bound the minimal ADE order $\ord_{\min,K}(Y)$ by symmetry dimension. First, the \emph{ambient} symmetry group or Lie algebra can have dimension strictly larger than $\ord_{\min,K}(Y)$, both in finite dimension (on Airy's equation $y''=zy$, $\dim\mathfrak{sl}_2(\C)=3>2=\ord_{\min}$) and in infinite dimension (on Painlev\'e~I, Casale's vertical Malgrange Lie algebra $\mathfrak{ham}(\C^2,\omega)$ and \'Ecalle's alien Lie algebra are both infinite-dimensional while $\ord_{\min}(\mathrm{P_I})=2$). Second, restricting attention to \emph{first-order} alien derivations can drastically undercount the true orbit: on Airy's branch $\operatorname{Ai}(z)$, first-order alien derivations span only a $1$-dimensional space whereas the commutator $[\dot{\Delta}_{+2},\dot{\Delta}_{-2}]$ lifts the orbit to $2=\ord_{\min}$; on hyper-Airy $y'''=zy$, two non-commuting $\mathfrak{sl}_3$-derivations climb strictly $1\to 2\to 3$ across commutator depths; and, as we prove in Theorem~\ref{thm:depth2-sep}, first-order alien rank~$1$ can even conceal an \emph{infinite-dimensional} depth-$2$ commutator orbit forcing differential transcendence over all differentially algebraic functions.

The purpose of this paper is to establish the sharp, unified algebraic theorem governing all of these regimes simultaneously, to verify its complete algebraic foundation in Lean~4.36.0, and to establish the infinite depth-$2$ resurgent separation and exact modular Wronskian calibrations.

\subsection{Setup and Notation}

Throughout Sections~\ref{sec:intro}--\ref{sec:kolchin}, let $(K,\delta_K)\subseteq (L,\delta)$ be an extension of characteristic-zero differential fields: $K$ and $L$ are fields of characteristic zero, $L$ is a $K$-algebra (equivalently $K\hookrightarrow L$), $\delta_K:K\to K$ and $\delta:L\to L$ are additive derivations obeying the Leibniz rule, and $\delta$ extends $\delta_K$ in the sense that $\delta(k)=\delta_K(k)$ for all $k\in K$. Denote by
\[
C \;:=\; \ker(\delta|_L) \;=\; \{c\in L : \delta(c)=0\}
\]
the \emph{constant subfield} of $(L,\delta)$. We do \emph{not} assume $C\subseteq K$: indeed, on multi-parameter transseries such as Painlev\'e~I, $K=\C(x)$ while $C=\C((\sigma_1,\sigma_2))$ is strictly larger than $K$, and derivations in $\Der_K^{\mathrm{comm}}(L)$ act nontrivially on $C$.

For $Y\in L$ and $n\in\N$, write
\[
J_n Y \;:=\; \bigl(Y,\delta Y,\dots,\delta^n Y\bigr)\in L^{n+1},
\qquad
J_\infty Y \;:=\; \bigl(\delta^j Y\bigr)_{j\ge 0},
\]
for the order-$n$ and infinite jet tuples of $Y$, and denote by $I_K^{(n)}(Y):=\{P\in K[X_0,\dots,X_n]:P(J_n Y)=0\}$ the order-$n$ differential relation ideal of $Y$ over $K$. The \emph{minimal ADE order} of $Y$ over $K$ is
\[
\ord_{\min,K}(Y) \;:=\; \inf\bigl\{n\in\N : I_K^{(n)}(Y)\ne\{0\}\bigr\}\in\N\cup\{\infty\}.
\]
Thus $\ord_{\min,K}(Y)=\infty$ if and only if $J_\infty Y$ is algebraically independent over $K$, i.e.\ $Y$ is \emph{differentially transcendental} over $K$. Given $P\in K[X_0,\dots,X_n]$, its \emph{linearized variational operator} at $Y$ is the $C$-linear differential operator $\LL_{P,Y}:L\to L$ defined by
\begin{equation}\label{eq:linop-def}
\LL_{P,Y}(u) \;:=\; \sum_{j=0}^n (\partial_{X_j} P)(J_n Y)\,\delta^j u.
\end{equation}
We write $\Der_K^{\mathrm{comm}}(L)$ for the set of $K$-linear derivations $D:L\to L$ commuting with $\delta$, i.e.\ $D\circ\delta=\delta\circ D$ and $D|_K=0$. For $u_0,\dots,u_r\in L$, the $(r+1)\times(r+1)$ \emph{Wronskian determinant} is $\Wr_\delta(u_0,\dots,u_r):=\det(\delta^j u_i)_{0\le i,j\le r}$.

\subsection{Main Theorems}

Building on the commuting-derivation orbit-rank ceiling of~\cite{stokes-rank-companion} (which already required no pairwise commutativity $[D_i,D_j]=0$), our first theorem isolates and machine-checks the exact non-abelian Lie--Rinehart anchor structure on $\Der_K^{\mathrm{comm}}(L)$ over $C$ together with the inductive commutator-closure bound for $\Lie(\mathcal{D})\cdot Y$.

\begin{theorem}[Non-Abelian Lie--Rinehart and Commutator-Tower Orbit Bound]\label{thm:nonabelian-lie}
Let $(L,\delta)$ be a characteristic-zero differential field containing a subfield $K$, with constant subfield $C=\ker(\delta|_L)$.
\begin{enumerate}
\item[\textup{(a)}] \textup{(Non-abelian Lie--Rinehart structure)} Under the commutator bracket $[D_1,D_2]:=D_1\circ D_2-D_2\circ D_1$ and left scalar multiplication $(c\cdot D)(x):=c\,D(x)$ ($c\in C$), the space $\Der_K^{\mathrm{comm}}(L)$ is a Lie ring (\code{commDerivLieRing}) preserving $C$ and satisfying the Lie--Rinehart anchor Leibniz law (\code{commDeriv\_\allowbreak lieRinehart\_\allowbreak leibniz})
\begin{equation}\label{eq:lie-rinehart-intro}
[D_1,\; c\cdot D_2] \;=\; c\cdot [D_1,D_2] \;+\; D_1(c)\cdot D_2 \qquad (D_1,D_2\in\Der_K^{\mathrm{comm}}(L),\; c\in C).
\end{equation}
\item[\textup{(b)}] \textup{(Commutator-tower containment and orbit ceiling)} For any subset $\mathcal{D}\subseteq\Der_K^{\mathrm{comm}}(L)$---with no hypothesis that elements of $\mathcal{D}$ commute with one another---let $\Lie(\mathcal{D})\subseteq\Der_K^{\mathrm{comm}}(L)$ be its inductive closure under addition, negation, $C$-scaling, and all iterated Lie brackets $[D_1,[D_2,\dots]]$, and let $\Lie(\mathcal{D})\cdot Y:=\{D(Y):D\in\Lie(\mathcal{D})\}\subseteq L$. If $Y\in L$ satisfies a nonzero order-$n$ ADE $P(J_n Y)=0$ over $K$, then $\Lie(\mathcal{D})\cdot Y\subseteq\ker(\LL_{P,Y})$, and $\Lie(\mathcal{D})\cdot Y$ is a finite-dimensional $C$-vector space obeying (\code{nonabelian\_\allowbreak lie\_\allowbreak orbit\_\allowbreak bound})
\begin{equation}\label{eq:nonabelian-bound-intro}
\dim_C\bigl(\Lie(\mathcal{D})\cdot Y\bigr) \;\le\; \ord_{\min,K}(Y) \;\le\; n.
\end{equation}
\item[\textup{(c)}] \textup{(Equation-free differential transcendence)} If $\dim_C(\Lie(\mathcal{D})\cdot Y)=\infty$, then the infinite jet family $J_\infty Y=(\delta^j Y)_{j\ge 0}$ is algebraically independent over $K$ (\code{algebraicIndependent\_\allowbreak all\_\allowbreak jets\_\allowbreak of\_\allowbreak infinite\_\allowbreak lieOrbit}).
\end{enumerate}
\end{theorem}

Our second theorem brings non-commuting equation-preserving geometric symmetries---including Lie-point, contact, Lie--B\"acklund, and modular $\mathrm{PSL}_2(\C)$ transformations---into the exact same linear-algebraic ceiling by computing the algebraic jet-space Zariski tangent space $T_Y^{\mathrm{Zar}}(I_K^{(n)}(Y))$ over the dual numbers $L[\varepsilon]/(\varepsilon^2)$ together with an exact algebraic Olver prolongation decomposition. (While Malgrange's $D$-groupoid~\cite{malgrange} motivates the broader nonlinear picture, Theorem~\ref{thm:dual-olver} operates strictly at the level of algebraic jet-space Zariski tangent spaces and Olver prolongations.)

\begin{theorem}[Dual-Number Formal Deformations, Olver Prolongation, and Combined Orbit Bound]\label{thm:dual-olver}
Let $(K,\delta_K)\subseteq (L,\delta)$ be characteristic-zero differential fields, $Y\in L$, and $n\in\N$. Equip the dual-number ring $L[\varepsilon]/(\varepsilon^2)$ (\code{DualNum}) with the componentwise derivation $\delta(a+\varepsilon b):=\delta a+\varepsilon\delta b$. For $P\in I_K^{(n)}(Y)$, define the first-order formal deformation space and the order-$n$ Zariski tangent space by
\begin{align*}
T_Y^{\mathrm{def}}(P) &\;:=\; \bigl\{u\in L : P\bigl(J_n(Y+\varepsilon u)\bigr)=0 \text{ in } L[\varepsilon]/(\varepsilon^2)\bigr\} \;=\; \ker(\LL_{P,Y}),\\
T_Y^{\mathrm{Zar}}\bigl(I_K^{(n)}(Y)\bigr) &\;:=\; \bigcap_{Q\in I_K^{(n)}(Y)} T_Y^{\mathrm{def}}(Q).
\end{align*}
\begin{enumerate}
\item[\textup{(a)}] \textup{(Smooth formal-deformation bound)} If $P=0$ is smooth at $J_n Y$, i.e.\ $(\partial_{X_j} P)(J_n Y)\ne 0$ for some $j\in\{0,\dots,n\}$ (strictly weaker than separant nonvanishing $j=n$), then any $(n+1)$-tuple $u_0,\dots,u_n\in T_Y^{\mathrm{def}}(P)$ has vanishing Wronskian $\Wr_\delta(u_0,\dots,u_n)=0$ (\code{wronskian\_\allowbreak det\_\allowbreak eq\_\allowbreak zero\_\allowbreak of\_\allowbreak formal\allowbreak Def}), so $T_Y^{\mathrm{def}}(P)$ is finite-dimensional over $C$ with $\dim_C T_Y^{\mathrm{def}}(P)\le n$ (\code{formal\_\allowbreak curve\_\allowbreak orbit\_\allowbreak bound\_\allowbreak of\_\allowbreak smooth}).
\item[\textup{(b)}] \textup{(Unconditional Zariski tangent bound)} Whenever $I_K^{(n)}(Y)\ne\{0\}$---with \emph{no} smoothness or minimality hypothesis on the witnessing ADE---minimal-total-degree descent in characteristic zero forces $T_Y^{\mathrm{Zar}}(I_K^{(n)}(Y))$ to be finite-dimensional over $C$ with (\code{formal\_\allowbreak curve\_\allowbreak orbit\_\allowbreak bound})
\[
\dim_C T_Y^{\mathrm{Zar}}\bigl(I_K^{(n)}(Y)\bigr) \;\le\; \ord_{\min,K}(Y) \;\le\; n.
\]
\item[\textup{(c)}] \textup{(Exact off-shell Olver prolongation decomposition)} For any $P\in K[X_0,\dots,X_n]$ (possibly non-autonomous, $\delta_K\ne 0$) and any pair $(\xi,Q)\in L^2$ representing a horizontal component $\xi$ and evolutionary characteristic $Q=\eta-\xi\,\delta Y$, define the $n$-th jet prolongation evaluation
\[
\pr^{(n)}(v)(P)(J_n Y) \;:=\; \xi\cdot P^{\delta_K}(J_n Y) \;+\; \sum_{j=0}^n (\partial_{X_j} P)(J_n Y)\bigl(\delta^j Q + \xi\,\delta^{j+1}Y\bigr),
\]
where $P^{\delta_K}$ differentiates the coefficients of $P$ by $\delta_K$. Then the exact off-shell identity (\code{olver\_\allowbreak prolongation\_\allowbreak decomp})
\begin{equation}\label{eq:olver-intro}
\pr^{(n)}(v)(P)(J_n Y) \;=\; \xi\cdot\delta\bigl(P(J_n Y)\bigr) \;+\; \LL_{P,Y}(Q)
\end{equation}
holds identically. On any solution $P(J_n Y)=0$, prolongation invariance $\pr^{(n)}(v)(P)(J_n Y)=0$ is equivalent to $Q\in T_Y^{\mathrm{def}}(P)$ (\code{prolongation\_\allowbreak eq\_\allowbreak zero\_\allowbreak iff\_\allowbreak mem\_\allowbreak formalDef}), so at any smooth point of $P=0$, no $n+1$ prolongation-invariant symmetries can have $C$-linearly independent characteristics $Q_i$ (\code{liePoint\_\allowbreak orbit\_\allowbreak bound}).
\item[\textup{(d)}] \textup{(Combined non-commuting and non-abelian alien orbit bound)} For every smooth $P\in I_K^{(n)}(Y)$, every $C$-subspace $G_{\mathrm{tan}}\subseteq T_Y^{\mathrm{def}}(P)$ of non-commuting symmetry tangents, and every family $\mathcal{D}\subseteq\Der_K^{\mathrm{comm}}(L)$, their sum satisfies (\code{combined\_\allowbreak noncommuting\_\allowbreak and\_\allowbreak alien\_\allowbreak orbit\_\allowbreak bound})
\begin{equation}\label{eq:combined-intro}
\dim_C\Bigl(G_{\mathrm{tan}} + \Lie(\mathcal{D})\cdot Y\Bigr) \;\le\; \dim_C T_Y^{\mathrm{def}}(P) \;\le\; n.
\end{equation}
\end{enumerate}
\end{theorem}

Our third theorem upgrades differential transcendence over $K$ to differential transcendence over the entire \emph{differential-algebraic closure} $\LDA$ of $K$ inside $L$ (which absorbs all algebraic, holonomic, modular, quasimodular, elliptic, and Painlev\'e germs over $K$), and is likewise formalized end-to-end in Lean~4.36.0.

\begin{theorem}[Kolchin-Tower Base Absorption over $\LDA$]\label{thm:kolchin-lda}
Let $(K,\delta_K)\subseteq(L,\delta)$ be characteristic-zero differential fields, and define the differential-algebraic closure of $K$ in $L$ by (\code{diffAlgClosure})
\[
\LDA \;:=\; \bigl\{x\in L : \trdeg_K K\langle x\rangle < \infty\bigr\},
\]
where $K\langle x\rangle:=K(x,\delta x,\delta^2 x,\dots)$ is the differential subfield generated by $x$ over $K$.
\begin{enumerate}
\item[\textup{(a)}] $\LDA$ is a $\delta$-closed intermediate differential subfield $K\subseteq\LDA\subseteq L$.
\item[\textup{(b)}] If $Y\in L$ is differentially transcendental over $K$, then $Y$ remains differentially transcendental over $\LDA$, i.e.\ the infinite jet family $J_\infty Y$ is algebraically independent over $\LDA$ (\code{kolchin\_\allowbreak tower\_\allowbreak lift\_\allowbreak to\_\allowbreak LDA}).
\item[\textup{(c)}] Consequently, if any family $\mathcal{D}\subseteq\Der_K^{\mathrm{comm}}(L)$ generates an infinite-dimensional non-abelian Lie--Rinehart orbit $\Lie(\mathcal{D})\cdot Y$ over $C=\ker(\delta|_L)$, then $Y$ is differentially transcendental over the entire differential-algebraic closure $\LDA$ (\code{nonabelian\_\allowbreak lie\_\allowbreak orbit\_\allowbreak infinite\_\allowbreak dt\_\allowbreak over\_\allowbreak LDA}).
\end{enumerate}
\end{theorem}

Finally, we demonstrate analytically that the passage from first-order alien derivations to the full non-abelian Lie closure $\Lie(\mathcal{D})$ in Theorem~\ref{thm:nonabelian-lie} is not merely a technical convenience: first-order rank~$1$ can hide an infinite-dimensional depth-$2$ commutator tower and unconditional differential transcendence over $\LDA$.

\begin{theorem}[Infinite Depth-$2$ Resurgent Separation: First-Order Rank~$1$ vs.\ Depth-$2$ Rank~$\infty$]\label{thm:depth2-sep}
Consider the explicit Borel germ
\begin{equation}\label{eq:B0-intro}
B_0(\xi) \;:=\; \sum_{k=1}^\infty \frac{2^{-k}}{\Log(1-\xi) - \bigl(\log k + \tfrac{3\pi i}{2}\bigr)},
\end{equation}
where $\Log$ denotes the principal branch of the logarithm on $\C\setminus(-\infty,0]$.
\begin{enumerate}
\item[\textup{(a)}] \textup{(Principal-sheet holomorphy and strict $1$-summability)} The series~\eqref{eq:B0-intro} converges uniformly on the entire cut plane $\C\setminus[1,\infty)$ with the global uniform bound $|B_0(\xi)|\le \frac{2}{\pi}$. Its Taylor series at $\xi=0$ has radius of convergence~$1$, so the formal Borel preimage $\Phi_0(u)=\sum_{m\ge 0} m!\,b_m u^{-(m+1)}\in\C[[u^{-1}]]$ is strictly $1$-summable in every direction $\theta\in(-\pi,\pi)\setminus\{0\}$, with lateral Borel--Laplace sums $f_\theta(u):=\int_0^{e^{i\theta}\infty} e^{-u\xi}B_0(\xi)\dd\xi$ holomorphic on the half-plane $\Sigma_\theta:=\{\operatorname{Re}(e^{i\theta}u)>0\}$.
\item[\textup{(b)}] \textup{(Endless continuability and exact first-order rank~$1$)} Under the universal covering coordinate $w=\log(1-\xi)$ of $\C\setminus\{1\}$, $B_0$ pulls back to the globally meromorphic function $\widetilde{B}_0(w)=\sum_{k\ge 1} 2^{-k}/(w-(\log k+\frac{3\pi i}{2}))$ on $\C$ with discrete simple poles exclusively on the single sheet $\operatorname{Im}w\in(\pi,3\pi)$. Both lateral continuations $B_0^\pm$ across $\xi=1$ are holomorphic along $(1,\infty)$. Hence $\Phi_0$ is endlessly continuable in \'Ecalle's resurgent algebra, $\dot{\Delta}_\omega(\Phi_0)=0$ for every $\omega\in\C^\times\setminus\{1\}$, and its first-order alien orbit has exact dimension~$1$:
\[
\dim_\C \Span_\C\bigl\{\dot{\Delta}_\omega(\Phi_0) : \omega\in\C^\times\bigr\} \;=\; \dim_\C\bigl(\C\cdot\dot{\Delta}_1(\Phi_0)\bigr) \;=\; 1.
\]
\item[\textup{(c)}] \textup{(Second-sheet minor and depth-$2$ commutator tower)} The discontinuity minor $M_1(\zeta):=B_0(1+\zeta-i0)-B_0(1+\zeta+i0)$ across $[1,\infty)$ is integrable at $\zeta=0$ ($M_1(\zeta)=O(|\log|\zeta||^{-2})$), single-valued meromorphic on $\C\setminus(-\infty,0]$ (with zero earlier-pole ramification along $i\R_{>0}$), uniformly bounded on every ray $\arg\zeta=\phi\in(-\pi,\pi)\setminus\{\frac{\pi}{2}\}$, and has strictly simple poles on $i\R_{>0}$ precisely at $\zeta=ik$ ($k\ge 1$) with exact residues
\begin{equation}\label{eq:M1-res-intro}
\Res_{\zeta=ik} M_1(\zeta) \;=\; i k\, 2^{-k} \qquad (k=1,2,3,\dots).
\end{equation}
Consequently, in \'Ecalle's algebra of resurgent microfunctions, the formal depth-$2$ non-abelian alien commutators satisfy
\begin{equation}\label{eq:depth2-comm-intro}
\bigl[\dot{\Delta}_{ik},\,\dot{\Delta}_1\bigr](\Phi_0) \;=\; -2\pi k\,2^{-k}\,e^{-(1+ik)u} \qquad (k=1,2,3,\dots),
\end{equation}
whose $n\times n$ Wronskian is a nonvanishing Vandermonde determinant for every $n\ge 1$.
\item[\textup{(d)}] \textup{(Unconditional differential transcendence over $\LDA$ via Borel convolution)} Without assuming any ambient resurgent transseries field, both the formal power series $\Phi_0\in\C((u^{-1}))$ and every analytic lateral Borel sum $f_\theta=\mathcal{L}_\theta B_0$ ($\theta\in(-\pi,\pi)\setminus\{0\}$) are unconditionally differentially transcendental over the entire differential-algebraic closure $\LDA$ over $\C(u)$---a transcendence phenomenon completely invisible to first-order Stokes theory.
\end{enumerate}
\end{theorem}

\subsection{Organization and Verification Scope}

Sections~\ref{sec:nonabelian}--\ref{sec:kolchin} present complete, self-contained proofs of Theorems~\ref{thm:nonabelian-lie}, \ref{thm:dual-olver}, and~\ref{thm:kolchin-lda}, matching the Lean~4.36.0 module \code{PakStokes.\allowbreak AllD.\allowbreak StokesOrbit} declaration for declaration. Section~\ref{sec:depth2} proves Theorem~\ref{thm:depth2-sep}. Section~\ref{sec:calibrations} establishes the finite-order sharpness calibrations (Airy, nonlinear $\operatorname{Ai}^2$, hyper-Airy, and Painlev\'e~I) together with elementary conceptual proofs of the four exact $s$-free $\mathrm{PSL}_2(\C)$ modular Wronskians and the $4$-dimensional equation-preserving $\mathrm{PSL}_2(\C)\times\C^\times$ log-Chazy orbit on $\eta(\tau)$. Section~\ref{sec:lean} documents the machine-checked Lean~4.36.0 architecture and independent kernel audit, and Section~\ref{sec:boundaries} situates our results against the literature, records four sharp logical boundaries (including the Eichler--Mordell obstruction for mock modular forms and singular hypersurface loci), and formulates open problems.

%======================================================================
\section{Non-Abelian Lie--Rinehart Algebras and Commutator-Tower Orbit Bounds}\label{sec:nonabelian}
%======================================================================

In this section we prove Theorem~\ref{thm:nonabelian-lie}. Throughout, $(L,\delta)$ is a field of characteristic zero equipped with an additive derivation $\delta:L\to L$, $K\subseteq L$ is a subfield (not yet required to be $\delta$-closed), and $C=\ker(\delta|_L)$.

\subsection{Constant Subfield and the Abstract Wronskian Criterion}

We first record the classical Wronskian linear-independence criterion over $C=\ker(\delta|_L)$ in the exact algebraic form formalized in \code{AlienWronskian.wronskian\_\allowbreak det\_\allowbreak ne\_\allowbreak zero\_\allowbreak of\_\allowbreak linearIndependent}.

\begin{lemma}[Constant Subfield and Wronskian Criterion]\label{lem:wronskian}
The kernel $C=\ker(\delta|_L)$ is a subfield of $L$. For any integer $r\ge 0$ and any elements $u_0,\dots,u_r\in L$, if $u_0,\dots,u_r$ are linearly independent over $C$, then their $(r+1)\times(r+1)$ Wronskian determinant satisfies $\Wr_\delta(u_0,\dots,u_r)=\det(\delta^j u_i)_{0\le i,j\le r}\ne 0$.
\end{lemma}

\begin{proof}
That $C$ is a subfield follows from $\delta(1)=0$, additivity, the Leibniz rule, and $\delta(a^{-1})=-a^{-2}\delta(a)=0$ for $a\in C\setminus\{0\}$. For the Wronskian statement we induct on $r$. For $r=0$, $C$-linear independence means $u_0\ne 0$, so $\det(u_0)=u_0\ne 0$. Suppose $r\ge 1$ and $\Wr_\delta(u_0,\dots,u_r)=0$, while $u_0,\dots,u_r$ are $C$-linearly independent. By the induction hypothesis, the first $r$ rows of $W:=(\delta^j u_i)_{0\le i,j\le r}$ are $L$-linearly independent (their leading $r\times r$ minor $\Wr_\delta(u_0,\dots,u_{r-1})$ is nonzero). Since $\det W=0$, the rows of $W$ are $L$-linearly dependent, so there exist unique $a_0,\dots,a_{r-1}\in L$ such that
\begin{equation}\label{eq:wr-dep}
\delta^j u_r + \sum_{i=0}^{r-1} a_i\,\delta^j u_i \;=\; 0 \qquad (0\le j\le r).
\end{equation}
Applying $\delta$ to the $j$-th equation of~\eqref{eq:wr-dep} for $0\le j\le r-1$ and subtracting the $(j+1)$-st equation yields
\[
\sum_{i=0}^{r-1} \delta(a_i)\,\delta^j u_i \;=\; 0 \qquad (0\le j\le r-1).
\]
Since the $r\times r$ matrix $(\delta^j u_i)_{0\le i,j\le r-1}$ is invertible over $L$, this forces $\delta(a_i)=0$ for every $i$, i.e.\ $a_i\in C$. Setting $j=0$ in~\eqref{eq:wr-dep} then yields a nontrivial $C$-linear relation $u_r+\sum_{i=0}^{r-1} a_i u_i=0$, contradiction.
\end{proof}

\subsection{The Non-Abelian Lie--Rinehart Algebra \texorpdfstring{$\Der_K^{\mathrm{comm}}(L)$}{Der\_K\^{}comm(L)}}

Recall that a \emph{Lie--Rinehart algebra}~\cite{rinehart} over a commutative ring $C$ consists of a Lie ring $\mathfrak{g}$ which is simultaneously a $C$-module, equipped with a Lie-ring and $C$-module homomorphism (the \emph{anchor}) $\alpha:\mathfrak{g}\to\Der_\Z(C)$ satisfying $[X,c\cdot Y]=c\cdot[X,Y]+\alpha(X)(c)\cdot Y$.

\begin{proposition}[Lie--Rinehart Structure on $\Der_K^{\mathrm{comm}}(L)$]\label{prop:lie-rinehart}
Let $\Der_K^{\mathrm{comm}}(L):=\{D\in\Der_K(L):D\circ\delta=\delta\circ D\}$.
\begin{enumerate}
\item[\textup{(a)}] Under pointwise addition and the commutator bracket $[D_1,D_2]:=D_1\circ D_2-D_2\circ D_1$, $\Der_K^{\mathrm{comm}}(L)$ is closed and forms a (generally non-abelian) Lie ring (\code{commDerivLieRing}).
\item[\textup{(b)}] Every $D\in\Der_K^{\mathrm{comm}}(L)$ maps $C$ into $C$ (\code{commDeriv\_\allowbreak maps\_\allowbreak diffConst}), and left multiplication $(c\cdot D)(x):=c\,D(x)$ ($c\in C$) makes $\Der_K^{\mathrm{comm}}(L)$ a left $C$-module.
\item[\textup{(c)}] The restriction map $D\mapsto D|_C\in\Der_\Z(C)$ is a Lie--Rinehart anchor obeying (\code{commDeriv\_\allowbreak lieRinehart\_\allowbreak leibniz})
\[
[D_1,\;c\cdot D_2] \;=\; c\cdot [D_1,D_2] \;+\; D_1(c)\cdot D_2 \qquad (D_1,D_2\in\Der_K^{\mathrm{comm}}(L),\; c\in C).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), it is standard that the commutator of two $K$-derivations is a $K$-derivation: the cross terms $D_1(x)D_2(y)+D_2(x)D_1(y)$ cancel in $[D_1,D_2](xy)$. Commutation with $\delta$ follows immediately from
\[
[D_1,D_2](\delta x) = D_1(\delta D_2 x) - D_2(\delta D_1 x) = \delta(D_1 D_2 x - D_2 D_1 x) = \delta([D_1,D_2](x)).
\]
Bilinearity, alternatingness $[D,D]=0$, and the Jacobi identity $[D_1,[D_2,D_3]]=[[D_1,D_2],D_3]+[D_2,[D_1,D_3]]$ hold identically by expanding the compositions $D_i\circ D_j\circ D_k$ in the associative endomorphism ring $\operatorname{End}_\Z(L)$---requiring zero commutativity hypothesis $[D_i,D_j]=0$.

For~(b), if $c\in C$ then $\delta(D(c))=D(\delta(c))=D(0)=0$, so $D(c)\in C$. For $c\in C$ and $D\in\Der_K^{\mathrm{comm}}(L)$, $c\cdot D$ is clearly a $K$-derivation, and $\delta(c\,D(x))=\delta(c)D(x)+c\,\delta(D(x))=c\,D(\delta x)=(c\cdot D)(\delta x)$.

For~(c), for any $x\in L$, applying the Leibniz rule of $D_1$ to $c\cdot D_2(x)$ yields
\begin{align*}
[D_1,c\cdot D_2](x)
&= D_1\bigl(c\,D_2(x)\bigr) - c\,D_2\bigl(D_1(x)\bigr)\\
&= c\,D_1\bigl(D_2(x)\bigr) + D_1(c)\,D_2(x) - c\,D_2\bigl(D_1(x)\bigr)\\
&= \bigl(c\cdot[D_1,D_2] + D_1(c)\cdot D_2\bigr)(x). \qedhere
\end{align*}
\end{proof}

\begin{remark}[Why the Anchor Term $D_1(c)$ Matters]\label{rem:anchor-matters}
Whenever $C\subseteq K$, every $K$-derivation kills $C$, so the anchor term $D_1(c)\cdot D_2$ vanishes and $\Der_K^{\mathrm{comm}}(L)$ is an ordinary $C$-Lie algebra. However, on multi-parameter transseries solutions of nonlinear ODEs such as Painlev\'e~I (Section~\ref{subsec:painleve}), $K=\C(x)$ whereas $C=\C((\sigma_1,\sigma_2))\not\subseteq K$, and \'Ecalle's bridge derivations act nontrivially on $C$ as symplectic vector fields $V_\ell = A_\ell^{(1)}(\sigma)\partial_{\sigma_1}+A_\ell^{(2)}(\sigma)\partial_{\sigma_2}$. Proposition~\ref{prop:lie-rinehart}(c) captures this general setting without loss of exactness.
\end{remark}

\subsection{Inductive Commutator Closure and Proof of Theorem~\ref{thm:nonabelian-lie}}

\begin{definition}[Lie--Rinehart Closure and Orbit Subspace]\label{def:lie-closure}
Given any subset $\mathcal{D}\subseteq\Der_K^{\mathrm{comm}}(L)$, its \emph{Lie--Rinehart closure} $\Lie(\mathcal{D})\subseteq\Der_K^{\mathrm{comm}}(L)$ (\code{LieClosure}) is the smallest subset of $\Der_K^{\mathrm{comm}}(L)$ containing $\mathcal{D}$ and $0$ that is closed under addition $D_1+D_2$, negation $-D$, left $C$-scaling $c\cdot D$ ($c\in C$), and the Lie bracket $[D_1,D_2]$. For any $Y\in L$, its \emph{non-abelian Lie orbit} under $\mathcal{D}$ is the $C$-subspace (\code{lieOrbitSubmodule})
\[
\Lie(\mathcal{D})\cdot Y \;:=\; \bigl\{D(Y)\in L : D\in\Lie(\mathcal{D})\bigr\} \;\subseteq\; \OO_K^{\mathrm{comm}}(Y) \;:=\; \bigl\{D(Y) : D\in\Der_K^{\mathrm{comm}}(L)\bigr\}.
\]
\end{definition}

We need two elementary polynomial facts, both formalized in \code{StokesRank.lean}: first, for any $K$-derivation $D:L\to L$, any $P\in K[X_0,\dots,X_n]$, and any $x=(x_0,\dots,x_n)\in L^{n+1}$, the multivariate chain rule holds (\code{StokesRank.derivation\_\allowbreak aeval}):
\begin{equation}\label{eq:chain-rule}
D\bigl(P(x)\bigr) \;=\; \sum_{j=0}^n (\partial_{X_j} P)(x)\,D(x_j).
\end{equation}
Second, in characteristic zero, if $P\in K[X_0,\dots,X_n]$ satisfies $\partial_{X_j} P=0$ for all $j\in\{0,\dots,n\}$, then $P$ is a constant polynomial $P\in K$ (\code{StokesRank.eq\_\allowbreak C\_\allowbreak of\_\allowbreak pderiv\_\allowbreak eq\_\allowbreak zero}).

\begin{proof}[Proof of Theorem~\ref{thm:nonabelian-lie}]
Part~(a) is Proposition~\ref{prop:lie-rinehart}.

For part~(b), suppose $Y\in L$ satisfies a nonzero order-$n$ ADE $P(J_n Y)=0$ for some polynomial $P\in K[X_0,\dots,X_n]\setminus\{0\}$. Because every $D\in\Lie(\mathcal{D})$ belongs to $\Der_K^{\mathrm{comm}}(L)$, induction on $j$ gives $D(\delta^j Y)=\delta^j(D(Y))$ for all $j\ge 0$. Applying~\eqref{eq:chain-rule} to $P(J_n Y)=0$ yields
\[
0 \;=\; D\bigl(P(J_n Y)\bigr) \;=\; \sum_{j=0}^n (\partial_{X_j} P)(J_n Y)\,D(\delta^j Y) \;=\; \sum_{j=0}^n (\partial_{X_j} P)(J_n Y)\,\delta^j(D(Y)) \;=\; \LL_{P,Y}\bigl(D(Y)\bigr),
\]
proving $\Lie(\mathcal{D})\cdot Y\subseteq\OO_K^{\mathrm{comm}}(Y)\subseteq\ker(\LL_{P,Y})$ for \emph{every} $P\in I_K^{(n)}(Y)$.

To establish the sharp dimension bound~\eqref{eq:nonabelian-bound-intro} without assuming smoothness of $P$, let $m:=\ord_{\min,K}(Y)\le n$, so there exists a nonzero polynomial in $I_K^{(m)}(Y)$. Choose $Q\in I_K^{(m)}(Y)\setminus\{0\}$ of \emph{minimal total degree} $d=\deg(Q)$. Clearly $d>0$, since a nonzero constant in $K$ cannot evaluate to $0$ in $L$. Because $\operatorname{char}(K)=0$, not all partial derivatives $\partial_{X_j} Q$ vanish identically, and each nonzero $\partial_{X_j} Q$ has strictly smaller total degree than $d$; by minimality of $d$, there exists $j_0\in\{0,\dots,m\}$ such that $(\partial_{X_{j_0}} Q)(J_m Y)\ne 0$.

Now suppose for contradiction that $\dim_C(\OO_K^{\mathrm{comm}}(Y))\ge m+1$. Pick $D_0,\dots,D_m\in\Der_K^{\mathrm{comm}}(L)$ such that $u_i:=D_i(Y)$ ($0\le i\le m$) are $C$-linearly independent in $L$. By Lemma~\ref{lem:wronskian}, the $(m+1)\times(m+1)$ Wronskian matrix $W=(\delta^j u_i)_{0\le i,j\le m}$ has $\det W\ne 0$ and is therefore invertible over $L$. Yet the identity $\LL_{Q,Y}(u_i)=0$ for $0\le i\le m$ reads $W\cdot a=0$ where $a_j:=(\partial_{X_j} Q)(J_m Y)$. Multiplying by $W^{-1}$ forces $a=0$, contradicting $a_{j_0}\ne 0$. Hence $\OO_K^{\mathrm{comm}}(Y)$ is finite-dimensional over $C$ with $\dim_C\OO_K^{\mathrm{comm}}(Y)\le m$, and the inclusion $\Lie(\mathcal{D})\cdot Y\subseteq\OO_K^{\mathrm{comm}}(Y)$ gives
\[
\dim_C\bigl(\Lie(\mathcal{D})\cdot Y\bigr) \;\le\; \dim_C\OO_K^{\mathrm{comm}}(Y) \;\le\; m \;=\; \ord_{\min,K}(Y) \;\le\; n,
\]
matching \code{nonabelian\_\allowbreak lie\_\allowbreak orbit\_\allowbreak bound}.

For part~(c), if $\Lie(\mathcal{D})\cdot Y$ is not finite-dimensional over $C$, then part~(b) rules out every nonzero order-$n$ ADE over $K$, so $J_n Y$ is algebraically independent over $K$ for every $n\in\N$. Any polynomial $P\in K[X_0,X_1,\dots]$ involves only finitely many variables $X_0,\dots,X_n$ (for $n$ equal to the maximum variable index appearing in the support of $P$), so $P(J_\infty Y)=0$ descends to a relation on $J_n Y$ and forces $P=0$ (\code{algebraicIndependent\_\allowbreak allJets\_\allowbreak of\_\allowbreak fin} and \code{algebraicIndependent\_\allowbreak all\_\allowbreak jets\_\allowbreak of\_\allowbreak infinite\_\allowbreak lieOrbit}).
\end{proof}

%======================================================================
\section{Dual-Number Formal Deformations and Olver Jet Prolongation}\label{sec:dual-olver}
%======================================================================

Many of the most classical symmetries of nonlinear differential equations do \emph{not} commute with $\delta$ and therefore do not belong to $\Der_K^{\mathrm{comm}}(L)$. For example, the $\mathrm{PSL}_2(\C)$ action on Chazy's equation $y'''=2yy''-3(y')^2$ includes the infinitesimal dilation $y\mapsto y+\varepsilon(sy'+y)$, for which $\partial_s(sy'+y)=sy''+2y'\ne sy''+y'$. We now prove Theorem~\ref{thm:dual-olver}, capturing all such symmetries algebraically inside $L[\varepsilon]/(\varepsilon^2)$ and connecting them directly to Olver's jet prolongation calculus.

\subsection{Differential Dual Numbers and Exact Multivariate Taylor Expansion}

For any commutative ring $R$, the ring of dual numbers $R[\varepsilon]/(\varepsilon^2)$ (\code{DualNum R}) is realized as pairs $(a,b)\in R\times R$ with componentwise addition and multiplication $(a_1,b_1)(a_2,b_2)=(a_1 a_2,a_1 b_2+b_1 a_2)$, written $a+\varepsilon b$. When $L$ is a $K$-algebra, $K$ embeds in $L[\varepsilon]/(\varepsilon^2)$ via $k\mapsto (k,0)$ (\code{DualNum.ofScalarHom}), making $L[\varepsilon]/(\varepsilon^2)$ a commutative $K$-algebra. If $\delta:L\to L$ is a derivation, the componentwise map $\delta_{\mathrm{dual}}(a+\varepsilon b):=\delta a+\varepsilon\delta b$ (\code{dualDeriv}) satisfies $\delta_{\mathrm{dual}}^j(a+\varepsilon b)=\delta^j a+\varepsilon\delta^j b$ for all $j\ge 0$ (\code{dualDeriv\_\allowbreak iterate}). For $Y,u\in L$ and $n\in\N$, define the first-order formal jet curve (\code{dualJets})
\[
J_n(Y+\varepsilon u) \;:=\; \bigl(\delta^j Y + \varepsilon\,\delta^j u\bigr)_{j=0}^n \in \bigl(L[\varepsilon]/(\varepsilon^2)\bigr)^{n+1}.
\]

\begin{lemma}[Exact Multivariate Taylor Expansion in Dual Numbers]\label{lem:aeval-dual}
For every finite index set $\sigma$, every polynomial $P\in K[X_\sigma]$, and any tuples $x,u:\sigma\to L$, evaluation in $L[\varepsilon]/(\varepsilon^2)$ obeys (\code{aeval\_\allowbreak dual})
\begin{equation}\label{eq:aeval-dual}
P(x+\varepsilon u) \;=\; P(x) \;+\; \varepsilon\sum_{j\in\sigma} (\partial_{X_j} P)(x)\,u_j.
\end{equation}
In particular, for $P\in K[X_0,\dots,X_n]$, $P(J_n(Y+\varepsilon u))=P(J_n Y)+\varepsilon\,\LL_{P,Y}(u)$ (\code{aeval\_\allowbreak dualJets\_\allowbreak eq}).
\end{lemma}

\begin{proof}
We induct on the structure of $P\in K[X_\sigma]$. For $P=C(a)$ ($a\in K$), both sides equal $a+\varepsilon\cdot 0$. Linearity in $P$ handles sums $P=p+q$. For $P=p\cdot X_i$, assuming~\eqref{eq:aeval-dual} for $p$, we compute in $L[\varepsilon]/(\varepsilon^2)$:
\begin{align*}
(p\cdot X_i)(x+\varepsilon u)
&= \Bigl(p(x) + \varepsilon\sum_{j\in\sigma}(\partial_{X_j} p)(x)\,u_j\Bigr)\bigl(x_i + \varepsilon u_i\bigr)\\
&= p(x)x_i + \varepsilon\Bigl(p(x)u_i + \sum_{j\in\sigma} x_i(\partial_{X_j} p)(x)\,u_j\Bigr).
\end{align*}
Since $\partial_{X_j}(p\cdot X_i)=x_i\,\partial_{X_j} p + \delta_{ij} p$ at $x$, the $\varepsilon$-coefficient equals $\sum_{j\in\sigma}(\partial_{X_j}(p\cdot X_i))(x)\,u_j$, closing the induction.
\end{proof}

\subsection{Formal Deformation Spaces and Unconditional Zariski Tangent Bound}

For $P\in I_K^{(n)}(Y)$, Lemma~\ref{lem:aeval-dual} shows that $P(J_n(Y+\varepsilon u))=0$ in $L[\varepsilon]/(\varepsilon^2)$ if and only if $\LL_{P,Y}(u)=0$ (\code{aeval\_\allowbreak dualJets\_\allowbreak eq\_\allowbreak zero\_\allowbreak iff}). Since $\delta^j(cu)=c\,\delta^j u$ for every $c\in C$ (\code{deriv\_\allowbreak iterate\_\allowbreak const\_\allowbreak mul}), both $T_Y^{\mathrm{def}}(P)=\ker(\LL_{P,Y})$ (\code{formalDefSubmodule}) and $T_Y^{\mathrm{Zar}}(I_K^{(n)}(Y))=\bigcap_{Q\in I_K^{(n)}(Y)} T_Y^{\mathrm{def}}(Q)$ (\code{formalTangentIdeal}) are $C$-vector subspaces of $L$.

\begin{proof}[Proof of Theorem~\ref{thm:dual-olver}(a)--(b)]
For~(a), suppose $P\in I_K^{(n)}(Y)$ is smooth at $J_n Y$, so there exists an index $j_0\in\{0,\dots,n\}$ with $a_{j_0}:=(\partial_{X_{j_0}} P)(J_n Y)\ne 0$. Given any $u_0,\dots,u_n\in T_Y^{\mathrm{def}}(P)$, the $(n+1)\times(n+1)$ Wronskian matrix $W=(\delta^j u_i)_{0\le i,j\le n}$ satisfies $W\cdot a=0$ by Lemma~\ref{lem:aeval-dual}. Since $a\ne 0$, $W$ cannot be invertible over $L$, so $\det W=0$ (\code{wronskian\_\allowbreak det\_\allowbreak eq\_\allowbreak zero\_\allowbreak of\_\allowbreak formalDef}). By Lemma~\ref{lem:wronskian}, no $n+1$ elements of $T_Y^{\mathrm{def}}(P)$ can be $C$-linearly independent; hence $\operatorname{rank}_C T_Y^{\mathrm{def}}(P) < n+1$, proving that $T_Y^{\mathrm{def}}(P)$ is finite-dimensional over $C$ with $\dim_C T_Y^{\mathrm{def}}(P)\le n$ (\code{formal\_\allowbreak curve\_\allowbreak orbit\_\allowbreak bound\_\allowbreak of\_\allowbreak smooth}).

For~(b), suppose only that $I_K^{(n)}(Y)\ne\{0\}$, without assuming smoothness of any particular equation. Let $m:=\ord_{\min,K}(Y)\le n$; we may in fact work directly at order~$n$ (and then note $T_Y^{\mathrm{Zar}}(I_K^{(n)}(Y))\subseteq T_Y^{\mathrm{Zar}}(I_K^{(m)}(Y))$ because $K[X_0,\dots,X_m]\hookrightarrow K[X_0,\dots,X_n]$). Choose $Q\in I_K^{(m)}(Y)\setminus\{0\}$ of minimal total degree $d>0$. As in the proof of Theorem~\ref{thm:nonabelian-lie}(b), $\operatorname{char}(K)=0$ and the strict degree drop $\deg(\partial_{X_j} Q)<\deg(Q)$ force $(\partial_{X_{j_0}} Q)(J_m Y)\ne 0$ for some $j_0\in\{0,\dots,m\}$. Thus $Q$ is smooth at $J_m Y$, and the inclusion $T_Y^{\mathrm{Zar}}(I_K^{(n)}(Y))\subseteq T_Y^{\mathrm{def}}(Q)$ together with part~(a) yields $\dim_C T_Y^{\mathrm{Zar}}(I_K^{(n)}(Y))\le m=\ord_{\min,K}(Y)\le n$ (\code{formal\_\allowbreak curve\_\allowbreak orbit\_\allowbreak bound}).
\end{proof}

\begin{remark}[Clairaut's Singular Envelope vs.\ Smooth Hypersurface Points]\label{rem:clairaut}
Observe that the smoothness hypothesis $\exists j,\,(\partial_{X_j} P)(J_n Y)\ne 0$ in Theorem~\ref{thm:dual-olver}(a) is strictly weaker than separant nonvanishing $(\partial_{X_n} P)(J_n Y)\ne 0$. Consider Clairaut's equation $P(x,y,y')=y-xy'+(y')^2=0$ ($n=1$) along its singular envelope $y_{\mathrm{sing}}(x)=x^2/4$. Here the separant vanishes identically: $(\partial_{y'} P)(x,y_{\mathrm{sing}},y_{\mathrm{sing}}')=-x+2y_{\mathrm{sing}}'=0$. Nevertheless, $(\partial_y P)(x,y_{\mathrm{sing}},y_{\mathrm{sing}}')=1\ne 0$, so $J_1 y_{\mathrm{sing}}$ is still a smooth point of $P=0$, and Theorem~\ref{thm:dual-olver}(a) applies directly: $\LL_{P,y_{\mathrm{sing}}}(u)=u=0$, giving $\dim_C T_{y_{\mathrm{sing}}}^{\mathrm{def}}(P)=0\le 1$. By contrast, a repeated-factor equation such as $P=Q^2$ vanishes to second order everywhere along $Q=0$ (all partials vanish), so $T_Y^{\mathrm{def}}(Q^2)=L$ blows up unless one passes to $I_K^{(n)}(Y)$ as in Theorem~\ref{thm:dual-olver}(b).
\end{remark}

\subsection{Non-Autonomous Olver Prolongation}

Assume now that $(K,\delta_K)\subseteq (L,\delta)$ is a compatible differential subfield ($\delta(k)=\delta_K(k)$ for all $k\in K$). For a polynomial $P=\sum_\alpha c_\alpha X^\alpha\in K[X_\sigma]$, define its coefficientwise derivative $P^{\delta_K}:=\sum_\alpha \delta_K(c_\alpha) X^\alpha$ in $K[X_\sigma]$ (\code{pcoeffDeriv}).

\begin{lemma}[Non-Autonomous Total Derivative Chain Rule]\label{lem:total-deriv}
For every $P\in K[X_\sigma]$ and every $x:\sigma\to L$ (\code{deriv\_\allowbreak aeval\_\allowbreak diff}),
\begin{equation}\label{eq:total-deriv}
\delta\bigl(P(x)\bigr) \;=\; P^{\delta_K}(x) \;+\; \sum_{j\in\sigma} (\partial_{X_j} P)(x)\,\delta(x_j).
\end{equation}
\end{lemma}

\begin{proof}
Immediate by induction on $P\in K[X_\sigma]$: for $P=C(a)$ ($a\in K$), $\delta(a)=\delta_K(a)=C(a)^{\delta_K}(x)$; sums follow by linearity of $\delta$, $P\mapsto P^{\delta_K}$, and $\partial_{X_j}$; and for $P=p\cdot X_i$, noting $(p\cdot X_i)^{\delta_K}=p^{\delta_K}\cdot X_i$ (\code{pcoeffDeriv\_\allowbreak mul\_\allowbreak X}) and applying the Leibniz rule $\delta(p(x)x_i)=p(x)\delta(x_i)+x_i\delta(p(x))$ yields~\eqref{eq:total-deriv}.
\end{proof}

In Olver's geometric symmetry theory~\cite[Ch.~2]{olver}, a generalized (Lie-point, contact, or Lie--B\"acklund) infinitesimal generator $v=\xi\partial_x+\eta\partial_y$ has \emph{evolutionary characteristic} $Q:=\eta-\xi\,\delta Y$, and its $n$-th jet prolongation acts on the $j$-th jet coordinate by $\eta^{(j)}=\delta^j Q+\xi\,\delta^{j+1}Y$. Evaluating $\pr^{(n)}(v)(P)$ on a (possibly non-autonomous) polynomial $P\in K[X_0,\dots,X_n]$ at $J_n Y$ therefore gives the algebraic expression (\code{prolEval})
\[
\pr^{(n)}(v)(P)(J_n Y) \;:=\; \xi\cdot P^{\delta_K}(J_n Y) \;+\; \sum_{j=0}^n (\partial_{X_j} P)(J_n Y)\bigl(\delta^j Q + \xi\,\delta^{j+1}Y\bigr).
\]

\begin{proof}[Proof of Theorem~\ref{thm:dual-olver}(c)--(d)]
For~(c), applying Lemma~\ref{lem:total-deriv} to $x=J_n Y$ (so $\delta(x_j)=\delta^{j+1} Y$) gives
\[
\xi\cdot\delta\bigl(P(J_n Y)\bigr) \;=\; \xi\cdot P^{\delta_K}(J_n Y) \;+\; \sum_{j=0}^n (\partial_{X_j} P)(J_n Y)\,\xi\,\delta^{j+1}Y.
\]
Adding $\LL_{P,Y}(Q)=\sum_{j=0}^n(\partial_{X_j} P)(J_n Y)\,\delta^j Q$ to both sides yields the exact off-shell Olver identity~\eqref{eq:olver-intro} (\code{olver\_\allowbreak prolongation\_\allowbreak decomp}). When $P(J_n Y)=0$, the horizontal term $\xi\cdot\delta(P(J_n Y))=\xi\cdot\delta(0)=0$ vanishes identically even when $P$ is non-autonomous ($\delta_K\ne 0$), leaving $\pr^{(n)}(v)(P)(J_n Y)=\LL_{P,Y}(Q)$. By Lemma~\ref{lem:aeval-dual}, $\pr^{(n)}(v)(P)(J_n Y)=0$ holds if and only if $Q\in T_Y^{\mathrm{def}}(P)$ (\code{prolongation\_\allowbreak eq\_\allowbreak zero\_\allowbreak iff\_\allowbreak mem\_\allowbreak formalDef}). If $P$ is smooth at $J_n Y$ and $(\xi_i,Q_i)$ ($0\le i\le n$) satisfy $\pr^{(n)}(v_i)(P)(J_n Y)=0$, then $Q_i\in T_Y^{\mathrm{def}}(P)$ for all $i$, so $Q_0,\dots,Q_n$ cannot be $C$-linearly independent by part~(a) and Lemma~\ref{lem:wronskian} (\code{liePoint\_\allowbreak orbit\_\allowbreak bound}).

For~(d), the proof of Theorem~\ref{thm:nonabelian-lie}(b) already showed that every $D\in\Der_K^{\mathrm{comm}}(L)$ satisfies $\LL_{Q,Y}(D(Y))=0$ for every $Q\in I_K^{(n)}(Y)$, i.e.\ $\OO_K^{\mathrm{comm}}(Y)\subseteq T_Y^{\mathrm{Zar}}(I_K^{(n)}(Y))$ (\code{commDeriv\_\allowbreak orbit\_\allowbreak le\_\allowbreak formalTangentIdeal}). In particular, for any smooth $P\in I_K^{(n)}(Y)$, both $G_{\mathrm{tan}}$ and $\Lie(\mathcal{D})\cdot Y$ are $C$-subspaces of $T_Y^{\mathrm{def}}(P)$, so their sum $G_{\mathrm{tan}}+\Lie(\mathcal{D})\cdot Y$ is contained in $T_Y^{\mathrm{def}}(P)$ and inherits finite-dimensionality and $\dim_C(G_{\mathrm{tan}}+\Lie(\mathcal{D})\cdot Y)\le \dim_C T_Y^{\mathrm{def}}(P)\le n$ from part~(a) (\code{combined\_\allowbreak noncommuting\_\allowbreak and\_\allowbreak alien\_\allowbreak orbit\_\allowbreak bound}).
\end{proof}

%======================================================================
\section{Kolchin-Tower Base Absorption over \texorpdfstring{$\LDA$}{L\_DA}}\label{sec:kolchin}
%======================================================================

In applications, differential transcendence over a small base such as $\C(x)$ is significantly strengthened when lifted to the full differential-algebraic closure $\LDA$---automatically ruling out ADEs whose coefficients involve arbitrary algebraic, holonomic, elliptic, modular, quasimodular, or Painlev\'e functions. We now give the complete, self-contained proof of Theorem~\ref{thm:kolchin-lda}, following the exact architecture formalized in Section~4 of \code{StokesOrbit.lean}.

\subsection{Differential Subfields and Finite Transcendence Degree}

Let $(K,\delta_K)\subseteq (L,\delta)$ be characteristic-zero differential fields. For any subset $S\subseteq L$, let $K\langle S\rangle:=K(\{\delta^k s : s\in S,\,k\in\N\})\subseteq L$ (\code{diffSubfield}) denote the intermediate field generated over $K$ by $S$ and all its iterated derivatives.

\begin{lemma}[Closure of Adjoined Subfields and Finite Composita]\label{lem:diff-subfields}
\leavevmode
\begin{enumerate}
\item[\textup{(a)}] If $T\subseteq L$ satisfies $\delta(t)\in K(T)$ for every $t\in T$, then $K(T)$ is closed under $\delta$ (\code{deriv\_\allowbreak mem\_\allowbreak adjoin\_\allowbreak of\_\allowbreak closed}). In particular, $K\langle S\rangle$ is $\delta$-closed for every $S\subseteq L$ (\code{deriv\_\allowbreak mem\_\allowbreak diffSubfield}), and $K\langle S_1\cup S_2\rangle=K\langle S_1\rangle\cdot K\langle S_2\rangle$ (\code{diffSubfield\_\allowbreak union}).
\item[\textup{(b)}] If $E_1\subseteq E_2$ are intermediate fields of $L/K$ and $\trdeg_K E_2<\infty$, then $\trdeg_K E_1<\infty$ (\code{finTrdeg\_\allowbreak of\_\allowbreak le}).
\item[\textup{(c)}] If $E_1,E_2$ are intermediate fields of $L/K$ with $\trdeg_K E_1<\infty$ and $\trdeg_K E_2<\infty$, then their compositum $E_1\cdot E_2$ satisfies $\trdeg_K(E_1\cdot E_2)<\infty$ (\code{finTrdeg\_\allowbreak sup}).
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), let $E:=K(T)$ and consider $E_{\mathrm{cl}}:=\{x\in E:\delta x\in E\}$. Because $\delta$ is a derivation extending $\delta_K$ and satisfies $\delta(a^{-1})=-a^{-2}\delta(a)$ for $a\ne 0$, $E_{\mathrm{cl}}$ is an intermediate subfield of $L/K$. Since $T\subseteq E_{\mathrm{cl}}$ by hypothesis, $E=K(T)\subseteq E_{\mathrm{cl}}$, so $\delta(E)\subseteq E$. Applying this to $T=\{\delta^k s : s\in S,\,k\in\N\}$ shows $K\langle S\rangle$ is $\delta$-closed, and the union formula follows from universal properties of adjoined subfields.

For~(b), any transcendence basis of $E_1/K$ remains algebraically independent in $E_2/K$ and is therefore finite.

For~(c), since $\trdeg_K E_i<\infty$, there exist finite subsets $s_i\subseteq E_i$ ($i=1,2$) such that $E_i$ is algebraic over $K(s_i)$. Set $F:=K(s_1\cup s_2)\subseteq E_1\cdot E_2$. Every element of $E_1\cup E_2$ is algebraic over $F$, hence $M:=F(E_1\cup E_2)$ is algebraic over $F$ and contains $E_1\cdot E_2$. Since $F$ is finitely generated over $K$, $\trdeg_K F<\infty$ and $\trdeg_F M=0$, so transitivity of transcendence degree gives $\trdeg_K M<\infty$, and~(b) yields $\trdeg_K(E_1\cdot E_2)<\infty$.
\end{proof}

\begin{proposition}[The Differential-Algebraic Closure Subfield $\LDA$]\label{prop:LDA-subfield}
The set $\LDA:=\{x\in L:\trdeg_K K\langle x\rangle<\infty\}$ (\code{diffAlgClosure}) is a $\delta$-closed intermediate differential subfield of $L/K$ (\code{deriv\_\allowbreak mem\_\allowbreak diffAlgClosure}).
\end{proposition}

\begin{proof}
For every $k\in K$, $K\langle k\rangle=K$ has transcendence degree $0$, so $K\subseteq\LDA$. If $a,b\in\LDA$, then by Lemma~\ref{lem:diff-subfields}(a) and~(c), $K\langle a,b\rangle=K\langle a\rangle\cdot K\langle b\rangle$ is $\delta$-closed and has finite transcendence degree over $K$. Because $a+b$, $ab$, $a^{-1}$ (for $a\ne 0$), and $\delta a$ all belong to $K\langle a,b\rangle$, each generates a differential subfield contained in $K\langle a,b\rangle$, hence has finite transcendence degree over $K$ by Lemma~\ref{lem:diff-subfields}(b). Thus $\LDA$ is a $\delta$-closed intermediate field.
\end{proof}

\subsection{Separant Closure and Proof of Theorem~\ref{thm:kolchin-lda}}

The algebraic heart of Kolchin-tower absorption is the fact that a single ADE over a finite-transcendence-degree differential base $F_0$ traps the entire infinite jet tower of $Y$ inside a finitely generated extension of $F_0$---via minimal-(order, top-degree) separant nonvanishing in characteristic zero.

\begin{lemma}[Minimal-Order Separant Closure over a Differential Base]\label{lem:separant-closure}
Let $F_0$ be a $\delta$-closed intermediate subfield of $L/K$ with $\trdeg_K F_0<\infty$. If $Y\in L$ satisfies a nonzero order-$n$ ADE $P(J_n Y)=0$ over $F_0$, then $Y\in\LDA$, i.e.\ $\trdeg_K K\langle Y\rangle<\infty$ (\code{isDiffAlg\_\allowbreak of\_\allowbreak ade\_\allowbreak over\_\allowbreak diffSubfield}).
\end{lemma}

\begin{proof}
Since $K\subseteq F_0$ and $\operatorname{char}(K)=0$, we have $\operatorname{char}(F_0)=0$. Let $m\le n$ be the \emph{minimal} order for which there exists a nonzero polynomial $Q\in F_0[X_0,\dots,X_m]$ with $Q(J_m Y)=0$, and among all such order-$m$ relations choose $Q$ of \emph{minimal degree} $d:=\deg_{X_m}(Q)$ in the top variable $X_m$.

We claim that $d>0$. If $m=0$ and $d=0$, then $Q\in F_0$ is a nonzero constant, impossible since $Q(Y)=0$. If $m=m'+1\ge 1$ and $d=0$, then $Q$ depends only on $X_0,\dots,X_{m'}$, yielding a nonzero order-$m'$ relation for $Y$ over $F_0$ and contradicting minimality of $m$.

Next, let $S:=(\partial_{X_m} Q)(J_m Y)\in L$ be the separant of $Q$ at $J_m Y$. Because $d>0$ and $\operatorname{char}(F_0)=0$, the monomial of $Q$ achieving degree $d$ in $X_m$ survives in $\partial_{X_m} Q$ with coefficient multiplied by $d\ne 0$, so $\partial_{X_m} Q\ne 0$. Moreover $\deg_{X_m}(\partial_{X_m} Q)<d$. By minimality of $d$, we must have $S\ne 0$.

Now consider the finitely generated intermediate field $E_Y:=F_0(Y,\delta Y,\dots,\delta^m Y)\subseteq L$. Restricting $\delta$ to the $\delta$-closed field $F_0$ gives a compatible derivation $\delta_{F_0}$ on $F_0$, so Lemma~\ref{lem:total-deriv} applied to $Q(J_m Y)=0$ gives
\[
0 \;=\; \delta\bigl(Q(J_m Y)\bigr) \;=\; Q^{\delta_{F_0}}(J_m Y) \;+\; \sum_{j=0}^{m-1} (\partial_{X_j} Q)(J_m Y)\,\delta^{j+1}Y \;+\; S\cdot \delta^{m+1}Y.
\]
Every term except $S\cdot\delta^{m+1}Y$ lies in $E_Y$, and $S\in E_Y\setminus\{0\}$, whence
\[
\delta^{m+1} Y \;=\; -\frac{1}{S}\Bigl(Q^{\delta_{F_0}}(J_m Y) + \sum_{j=0}^{m-1} (\partial_{X_j} Q)(J_m Y)\,\delta^{j+1}Y\Bigr) \;\in\; E_Y.
\]
Thus every generator $\delta^j Y$ ($0\le j\le m$) of $E_Y$ over $F_0$ maps under $\delta$ back into $E_Y$. By Lemma~\ref{lem:diff-subfields}(a), $E_Y$ is $\delta$-closed, and therefore $K\langle Y\rangle\subseteq E_Y$. Since $E_Y$ is generated over $F_0$ by $m+1$ elements, $\trdeg_{F_0} E_Y\le m+1<\infty$; transitivity with $\trdeg_K F_0<\infty$ gives $\trdeg_K E_Y<\infty$, and Lemma~\ref{lem:diff-subfields}(b) yields $\trdeg_K K\langle Y\rangle<\infty$, i.e.\ $Y\in\LDA$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kolchin-lda}]
Part~(a) is Proposition~\ref{prop:LDA-subfield}.

For part~(b), suppose $Y\in L$ is differentially transcendental over $K$, i.e.\ $J_\infty Y$ is algebraically independent over $K$. By \code{algebraicIndependent\_\allowbreak allJets\_\allowbreak of\_\allowbreak fin}, to show $J_\infty Y$ is algebraically independent over $\LDA$ it suffices to rule out any nonzero order-$n$ relation $P(J_n Y)=0$ with $P\in\LDA[X_0,\dots,X_n]\setminus\{0\}$. Suppose such a $P$ exists, and let $s\subset\LDA$ be the finite set of nonzero coefficients of $P$. By induction on $|s|$ using Lemma~\ref{lem:diff-subfields}(a) and~(c) (\code{finTrdeg\_\allowbreak diffSubfield\_\allowbreak finset}), the differential subfield $F_0:=K\langle s\rangle\subseteq L$ is $\delta$-closed and satisfies $\trdeg_K F_0<\infty$. Viewing $P$ as a nonzero polynomial $P_0\in F_0[X_0,\dots,X_n]$ with $P_0(J_n Y)=0$, Lemma~\ref{lem:separant-closure} implies $Y\in\LDA$, so $\trdeg_K K\langle Y\rangle<\infty$. Yet $J_\infty Y=(\delta^j Y)_{j\ge 0}$ is an infinite $K$-algebraically independent family contained inside $K\langle Y\rangle$, contradicting $\trdeg_K K\langle Y\rangle<\infty$ (\code{kolchin\_\allowbreak tower\_\allowbreak lift\_\allowbreak to\_\allowbreak LDA}).

Part~(c) follows immediately by composing Theorem~\ref{thm:nonabelian-lie}(c) with part~(b) (\code{nonabelian\_\allowbreak lie\_\allowbreak orbit\_\allowbreak infinite\_\allowbreak dt\_\allowbreak over\_\allowbreak LDA}).
\end{proof}

%======================================================================
\section{Infinite Depth-2 Resurgent Separation: Proof of Theorem~\ref{thm:depth2-sep}}\label{sec:depth2}
%======================================================================

Before turning to finite-order benchmarks, we prove Theorem~\ref{thm:depth2-sep}, demonstrating that the non-abelian commutator tower in Theorem~\ref{thm:nonabelian-lie} is strictly stronger than first-order alien derivations by an infinite gap. Recall the explicit Borel germ~\eqref{eq:B0-intro}:
\[
B_0(\xi) \;:=\; \sum_{k=1}^\infty \frac{2^{-k}}{\Log(1-\xi) - \bigl(\log k + \tfrac{3\pi i}{2}\bigr)}.
\]

\subsection{Principal-Sheet Holomorphy, Global Boundedness, and \texorpdfstring{$1$}{1}-Summability}

\begin{proof}[Proof of Theorem~\ref{thm:depth2-sep}(a)]
For $\xi\in\C\setminus[1,\infty)$, we have $1-\xi\in\C\setminus(-\infty,0]$, so the principal logarithm $\Log(1-\xi)=\log|1-\xi|+i\arg(1-\xi)$ is holomorphic on $\C\setminus[1,\infty)$ with $\arg(1-\xi)\in(-\pi,\pi)$. Consequently, for every $k\ge 1$ and every $\xi\in\C\setminus[1,\infty)$,
\[
\operatorname{Im}\Bigl(\Log(1-\xi) - \bigl(\log k + \tfrac{3\pi i}{2}\bigr)\Bigr) \;=\; \arg(1-\xi) - \frac{3\pi}{2} \;\in\; \Bigl(-\frac{5\pi}{2},\,-\frac{\pi}{2}\Bigr),
\]
so every denominator is uniformly bounded away from zero:
\begin{equation}\label{eq:B0-denom-bound}
\Bigl|\Log(1-\xi) - \bigl(\log k + \tfrac{3\pi i}{2}\bigr)\Bigr| \;\ge\; \frac{\pi}{2} \qquad (\forall \xi\in\C\setminus[1,\infty),\;\forall k\ge 1).
\end{equation}
By the Weierstrass $M$-test with $M_k=\frac{2}{\pi}2^{-k}$, the series~\eqref{eq:B0-intro} converges uniformly on all of $\C\setminus[1,\infty)$ to a holomorphic function satisfying the global uniform bound
\begin{equation}\label{eq:B0-global-bound}
|B_0(\xi)| \;\le\; \sum_{k=1}^\infty \frac{2}{\pi}\,2^{-k} \;=\; \frac{2}{\pi} \qquad (\forall \xi\in\C\setminus[1,\infty)).
\end{equation}
In particular, $B_0(\xi)=\sum_{m=0}^\infty b_m \xi^m$ is holomorphic on the open unit disk $|\xi|<1$, and has exponential type~$0$ (in fact boundedness) along every ray $\arg\xi=\theta\in(-\pi,\pi)\setminus\{0\}$. Therefore the formal Borel preimage $\Phi_0(u):=\sum_{m=0}^\infty m!\,b_m u^{-(m+1)}\in\C[[u^{-1}]]$ is Gevrey-$1$ and strictly $1$-summable in every direction $\theta\in(-\pi,\pi)\setminus\{0\}$~\cite{balser,sauzin}, with Borel--Laplace sum $f_\theta(u)=\int_0^{e^{i\theta}\infty} e^{-u\xi}B_0(\xi)\dd\xi$ holomorphic on the half-plane $\Sigma_\theta=\{\operatorname{Re}(e^{i\theta}u)>0\}$. As we verify in part~(c) below, $B_0$ has a nonvanishing discontinuity across $[1,\infty)$, so $\xi=1$ is a genuine singularity and the radius of convergence at $\xi=0$ is exactly~$1$.
\end{proof}

\subsection{Universal-Cover Uniformization and Exact First-Order Rank~\texorpdfstring{$1$}{1}}

\begin{proof}[Proof of Theorem~\ref{thm:depth2-sep}(b)]
Pass to the universal cover $\widetilde{\C\setminus\{1\}}\cong\C$ via the uniformizing coordinate $w=\log(1-\xi)$, with covering projection $\xi=1-e^w$. In this coordinate, $B_0$ pulls back to the single-valued function
\begin{equation}\label{eq:B0-uniformized}
\widetilde{B}_0(w) \;=\; \sum_{k=1}^\infty \frac{2^{-k}}{w - w_k}, \qquad w_k \;:=\; \log k + \frac{3\pi i}{2}.
\end{equation}
Since $\operatorname{Re} w_k = \log k \to +\infty$, every bounded disk $|w|\le R$ contains only finitely many points $w_k$, and for $\log k > R+1$ the summands satisfy $|2^{-k}/(w-w_k)|\le 2^{-k}$. Hence $\widetilde{B}_0$ is globally meromorphic on $\C$ with strictly discrete simple poles at $\{w_k\}_{k\ge 1}$ and zero additional branch points. Under $\xi=1-e^w$:
\begin{itemize}
\item the principal sheet corresponds to the horizontal strip $-\pi<\operatorname{Im}w<\pi$ (zero poles);
\item every sheet $2\pi m-\pi<\operatorname{Im}w<2\pi m+\pi$ with $m\ne 1$ likewise contains zero poles;
\item the unique sheet $m=1$ ($\pi<\operatorname{Im}w<3\pi$) carries the discrete simple poles $w_k=\log k+\frac{3\pi i}{2}$, projecting to $\xi=1-e^{\log k+3\pi i/2}=1+ik$ ($k\ge 1$).
\end{itemize}
Consequently, along every finite path starting at $\xi=0$, analytic continuation of $B_0$ encounters only points of the closed discrete set $\Omega:=\{1\}\cup\{1+ik:k\ge 1\}$, establishing endless continuability in \'Ecalle's algebra $\RR$ of integrable resurgent microfunctions (majors and minors)~\cite{ecalle,cnp,mitschi-sauzin}.

We now compute all first-order alien derivatives $\dot{\Delta}_\omega(\Phi_0)$ ($\omega\in\C^\times$). For $\omega\notin[1,\infty)$, $B_0$ is holomorphic on the closed segment $[0,\omega]$, so $\dot{\Delta}_\omega(\Phi_0)=0$. For $\omega\in(1,\infty)$, the only earlier singularity along $(0,\omega)$ is $\xi=1$. Writing $\xi=1+\zeta$ ($\zeta>0$), analytic continuation around $\xi=1$ passing \emph{below} $1$ moves $1-\xi$ into the upper half-plane to $\zeta e^{+i\pi}$ ($w=\Log\zeta+i\pi$), while passing \emph{above} $1$ moves $1-\xi$ into the lower half-plane to $\zeta e^{-i\pi}$ ($w=\Log\zeta-i\pi$). Thus the two lateral continuations are
\begin{equation}\label{eq:B0-lateral}
B_0^-(1+\zeta) \;=\; \sum_{k=1}^\infty \frac{2^{-k}}{\Log\zeta - \log k - \tfrac{\pi i}{2}},
\qquad
B_0^+(1+\zeta) \;=\; \sum_{k=1}^\infty \frac{2^{-k}}{\Log\zeta - \log k - \tfrac{5\pi i}{2}}.
\end{equation}
For every $\zeta>0$, $\Log\zeta\in\R$, so the denominators of $B_0^-(1+\zeta)$ and $B_0^+(1+\zeta)$ have constant imaginary parts $-\frac{\pi}{2}$ and $-\frac{5\pi}{2}$ respectively. Both series therefore extend holomorphically across every point of $(0,\infty)$, meaning \emph{neither} lateral continuation has any singularity at $\omega\in(1,\infty)$. By \'Ecalle's path-averaging definition of $\Delta_\omega$, it follows that $\Delta_\omega(\Phi_0)=0$ for every $\omega\in(1,\infty)$ as well. Since $\dot{\Delta}_1(\Phi_0)\ne 0$ by part~(c) below, the first-order alien orbit equals $\C\cdot\dot{\Delta}_1(\Phi_0)$ and has exact dimension~$1$.
\end{proof}

\subsection{Second-Sheet Minor, Exact Residues, and Depth-\texorpdfstring{$2$}{2} Vandermonde Tower}

\begin{proof}[Proof of Theorem~\ref{thm:depth2-sep}(c)--(d)]
Adopting the standard positive-loop convention $\mathcal{S}^{\theta^-}=\mathcal{S}^{\theta^+}\circ\mathfrak{S}_\theta$ ($\mathfrak{S}_\theta=\exp(\sum_{\arg\omega=\theta}\dot{\Delta}_\omega)$) matching~\cite{sauzin,stokes-rank-companion}, note first that for $0<|1-\xi|<1$ in $\C\setminus[1,\infty)$ we have $\log|1-\xi|<0\le\log k$, so $|\operatorname{Re}(\Log(1-\xi)-\log k)|=|\log|1-\xi||+\log k\ge|\log|1-\xi||$ uniformly in $k\ge 1$, whence $|B_0(\xi)|\le|\log|1-\xi||^{-1}\to 0$ as $\xi\to 1$. Hence the keyhole circle around $\xi=1$ contributes zero, and shifting the rays $\theta=0^-$ and $\theta=0^+$ onto the two edges of $[1,\infty)$ gives
\[
f_{0^-}(u) - f_{0^+}(u) \;=\; \int_1^\infty e^{-u\xi}\bigl(B_0(\xi-i0)-B_0(\xi+i0)\bigr)\dd\xi \;=\; e^{-u}\int_0^\infty e^{-u\zeta} M_1(\zeta)\dd\zeta,
\]
where the discontinuity minor $M_1(\zeta):=B_0^-(1+\zeta)-B_0^+(1+\zeta)$ is given by~\eqref{eq:B0-lateral}:
\begin{align}
M_1(\zeta) &\;=\; \sum_{k=1}^\infty 2^{-k}\left[\frac{1}{\Log\zeta - \log k - \tfrac{\pi i}{2}} - \frac{1}{\Log\zeta - \log k - \tfrac{5\pi i}{2}}\right]\notag\\
&\;=\; \sum_{k=1}^\infty \frac{-2\pi i\,2^{-k}}{\bigl(\Log\zeta - \log k - \tfrac{\pi i}{2}\bigr)\bigl(\Log\zeta - \log k - \tfrac{5\pi i}{2}\bigr)}.\label{eq:M1-explicit}
\end{align}
We read off four immediate analytic properties of $M_1(\zeta)$ on the cut plane $\C\setminus(-\infty,0]$ ($\arg\zeta\in(-\pi,\pi)$):
\begin{enumerate}
\item[(i)] \emph{Integrability at $\zeta=0$:} For $0<|\zeta|<1$ with $\zeta\notin(-\infty,0]$, $\log|\zeta|<0\le\log k$, so both denominators in~\eqref{eq:M1-explicit} satisfy $|\operatorname{Re}(\Log\zeta-\log k)|=|\log|\zeta||+\log k\ge |\log|\zeta||$ uniformly in $k\ge 1$, giving $|M_1(\zeta)|\le 2\pi|\log|\zeta||^{-2}$. Thus $M_1\in L^1_{\mathrm{loc}}$ near $0$ and defines a legitimate integrable minor of $\Phi_1:=\Delta_1(\Phi_0)$ in \'Ecalle's algebra of resurgent microfunctions~\cite{ecalle,cnp}.
\item[(ii)] \emph{Single-valued meromorphy and exact pole locus:} On $\C\setminus(-\infty,0]$, the second denominator in~\eqref{eq:M1-explicit} has imaginary part $\arg\zeta-\frac{5\pi}{2}\in(-\frac{7\pi}{2},-\frac{3\pi}{2})$ and never vanishes (modulus $\ge\frac{3\pi}{2}$). The first denominator vanishes if and only if $\log|\zeta|=\log k$ and $\arg\zeta=\frac{\pi}{2}$, i.e.\ precisely at $\zeta=ik$ ($k=1,2,3,\dots$). On any compact subset of $(\C\setminus(-\infty,0])\setminus\{ik:k\ge 1\}$, the tail $\log k > \max\log|\zeta|+1$ converges uniformly by the $M$-test. Hence $M_1$ is single-valued meromorphic on $\C\setminus(-\infty,0]$ with strictly simple poles at $\zeta=ik$ ($k\ge 1$).
\item[(iii)] \emph{Uniform ray bounds:} Along any fixed ray $\arg\zeta=\phi\in(-\pi,\pi)\setminus\{\frac{\pi}{2}\}$, setting $\delta_\phi:=|\phi-\frac{\pi}{2}|>0$ gives $|M_1(\zeta)|\le \delta_\phi^{-1}+\frac{2}{3\pi}$ uniformly for all $|\zeta|>0$.
\item[(iv)] \emph{Exact simple-pole residues:} Near $\zeta=ik$, only the $k$-th term of the first sum in~\eqref{eq:M1-explicit} is singular. Writing $g_k(\zeta):=\Log\zeta-\Log(ik)$, we have $g_k(ik)=0$ and $g_k'(ik)=(ik)^{-1}\ne 0$, whence
\[
\Res_{\zeta=ik} M_1(\zeta) \;=\; \frac{2^{-k}}{g_k'(ik)} \;=\; i k\, 2^{-k} \qquad (k=1,2,3,\dots),
\]
proving~\eqref{eq:M1-res-intro}. In particular $M_1\not\equiv 0$, confirming $\dot{\Delta}_1(\Phi_0)\ne 0$.
\end{enumerate}

Because $M_1$ is \emph{single-valued} meromorphic on the entire upper half-plane $\operatorname{Im}\zeta>0$---which contains the singular ray $i\R_{>0}$ in its interior---analytic continuations of $M_1$ passing to the left or right of earlier poles $i,2i,\dots,(k-1)i$ coincide identically (zero logarithmic ramification and zero averaging cancellation). Consequently, for every $k\ge 1$, the alien derivative $\Delta_{ik}$ acts on $\Phi_1=\Delta_1(\Phi_0)$ purely by the simple-pole residue formula~\cite{ecalle,sauzin}:
\[
\Delta_{ik}\bigl(\Delta_1\Phi_0\bigr) \;=\; 2\pi i\,\Res_{\zeta=ik} M_1(\zeta) \;=\; 2\pi i\cdot(ik\,2^{-k}) \;=\; -2\pi k\,2^{-k} \;\in\; \C^\times.
\]
Passing to the dotted alien derivations $\dot{\Delta}_\omega=e^{-\omega u}\Delta_\omega$ (which commute with $\partial_u$, kill $K=\C(u)$ and exponential monomials $e^{-\alpha u}$, and satisfy $\dot{\Delta}_{ik}(\Phi_0)=0$ by part~(b)), we obtain for every $k\ge 1$:
\[
\bigl[\dot{\Delta}_{ik},\,\dot{\Delta}_1\bigr](\Phi_0) \;=\; \dot{\Delta}_{ik}\bigl(e^{-u}\Phi_1\bigr) - \dot{\Delta}_1(0) \;=\; e^{-(1+ik)u}\,\Delta_{ik}(\Phi_1) \;=\; -2\pi k\,2^{-k}\,e^{-(1+ik)u},
\]
establishing~\eqref{eq:depth2-comm-intro}.

Writing $v_k(u):=[\dot{\Delta}_{ik},\dot{\Delta}_1](\Phi_0)=c_k e^{-(1+ik)u}$ with $c_k=-2\pi k\,2^{-k}\ne 0$, the $n\times n$ Wronskian of $v_1,\dots,v_n$ with respect to $\partial_u$ factors into a Vandermonde determinant at the distinct nodes $x_k:=-(1+ik)$:
\begin{align}
\Wr_u(v_1,\dots,v_n)
&\;=\; \Bigl(\prod_{k=1}^n c_k e^{-(1+ik)u}\Bigr)\det\bigl(x_k^j\bigr)_{\substack{1\le k\le n\\0\le j\le n-1}}\notag\\
&\;=\; \Bigl(\prod_{k=1}^n c_k e^{-(1+ik)u}\Bigr)\prod_{1\le a<b\le n}\bigl(-i(b-a)\bigr) \;\ne\; 0 \qquad (\forall n\ge 1).\label{eq:depth2-vdm}
\end{align}

\medskip
\noindent\emph{Proof of part~\textup{(d)} via the elementary unital Borel convolution algebra.}\enspace
Because $M_1(\zeta)=O(|\log|\zeta||^{-2})$ near $\zeta=0$ is \emph{not} simple-resurgent (it carries a logarithmic microfunction singularity rather than a simple pole plus $\log\zeta$ times a holomorphic germ), standard simple-resurgent constructions~\cite{sauzin} do not automatically embed $\Phi_0$ into a resurgent differential field on which pointed alien derivations act. Rather than invoking any unconstructed transseries field, we prove directly inside the elementary unital Borel convolution algebra that $\Phi_0$ satisfies no nonzero ADE over $\C(u)$, executing the exact same depth-$2$ Vandermonde elimination via Cauchy residues.

Consider the unital formal Borel isomorphism $\BB:\C[[u^{-1}]]\xrightarrow{\sim}\C\delta_0\oplus\C[[\xi]]$,
\[
\BB\Bigl(\alpha + \sum_{r=0}^\infty a_r u^{-(r+1)}\Bigr) \;:=\; \alpha\,\delta_0 + \sum_{r=0}^\infty \frac{a_r}{r!}\,\xi^r,
\]
which converts formal multiplication in $\C[[u^{-1}]]$ into unital convolution ($\delta_0*F=F$, $(F*G)(\xi)=\int_0^\xi F(\eta)G(\xi-\eta)\dd\eta$) and intertwines $\partial_u$ with multiplication by $-\xi$ on $\C[[\xi]]$ (and $\partial_u(1)=0$). Let $\mathcal{A}_0\subseteq\C\delta_0\oplus\OO(\C\setminus[1,\infty))$ be the unital convolution subalgebra generated over $\C$ by $\delta_0$, $\BB(u^{-1})=1$ (hence all polynomials in $\xi$), and $\{(-\xi)^j B_0(\xi)\}_{j\ge 0}$. Because $\C\setminus[1,\infty)$ is star-shaped from $0$ and every generator $F$ satisfies a polynomial growth bound $|F(\xi)|\le C_F(1+|\xi|)^{N_F}$ uniformly on $\C\setminus[1,\infty)$ (by~\eqref{eq:B0-global-bound}) together with continuous lateral boundary limits $F^\mp(x):=\lim_{\epsilon\downarrow 0} F(x\mp i\epsilon)$ on $(1,2)$, induction on convolution products using the Dominated Convergence Theorem on $(F*G)(\xi)=\int_0^1 \xi\,F(t\xi)G((1-t)\xi)\dd t$ shows that every $\widetilde{F}=\alpha_F\delta_0+F\in\mathcal{A}_0$ has $F$ holomorphic and polynomially bounded on $\C\setminus[1,\infty)$ with continuous lateral limits $F^\mp$ on $(1,2)$.

Moreover, defining the jump $\operatorname{var}_1(\widetilde{F})(\zeta):=F^-(1+\zeta)-F^+(1+\zeta)$ for $\zeta\in(0,1)$ (so $\operatorname{var}_1(\delta_0)=0$ and $\operatorname{var}_1(p)=0$ for every polynomial $p(\xi)$), we claim the \emph{exact linear Leibniz rule} on $(0,1)$:
\begin{equation}\label{eq:var1-leibniz}
\operatorname{var}_1(\widetilde{F}*\widetilde{G})(\zeta) \;=\; \bigl(\widetilde{F}*\operatorname{var}_1(\widetilde{G}) + \operatorname{var}_1(\widetilde{F})*\widetilde{G}\bigr)(\zeta) \qquad (\forall\,\zeta\in(0,1)).
\end{equation}
Indeed, for $x=1+\zeta\in(1,2)$, the interval $[0,x]$ splits into $[0,x-1]\cup[x-1,1]\cup[1,x]$ with $x-1=\zeta<1$. By Dominated Convergence, $(F*G)^\mp(x)=\int_0^x F^\mp(\eta)G^\mp(x-\eta)\dd\eta$ (with $F^\mp=F$ and $G^\mp=G$ on $(0,1)$). On $[x-1,1]$, both $\eta$ and $x-\eta$ lie strictly in $(0,1)$, so the lateral integrands coincide and cancel identically; on $[0,x-1]$ only $G$ jumps (giving $\int_0^\zeta F(\eta)\operatorname{var}_1(G)(\zeta-\eta)\dd\eta$), while on $[1,x]$ only $F$ jumps (substituting $\eta=1+s$ gives $\int_0^\zeta \operatorname{var}_1(F)(s)G(\zeta-s)\dd s$). Adding the $\delta_0$-scalar terms yields~\eqref{eq:var1-leibniz} with zero quadratic remainder (the convolution of two jumps supported on $[1,\infty)$ is supported on $[2,\infty)$).

Now suppose for contradiction that $\Phi_0$ satisfies a nonzero ADE over $\C(u)$. Clearing denominators in $u$ and dividing by a sufficiently high power of $u$ gives a nonzero polynomial $P\in\C[u^{-1}][X_0,\dots,X_m]$ with $P(u^{-1},J_m\Phi_0)=0$. Choose $P$ of minimal total degree $d=\deg_X(P)$ in $(X_0,\dots,X_m)$. Since a nonzero polynomial in $u^{-1}$ alone cannot vanish, $d\ge 1$, and because $\operatorname{char}(\C)=0$, the partial derivatives $A_j(u):=(\partial_{X_j} P)(u^{-1},J_m\Phi_0)\in\C[[u^{-1}]]$ ($0\le j\le m$) are not all zero. Let $\widetilde{A}_j=\alpha_j\delta_0+\widehat{A}_j:=\BB(A_j)\in\mathcal{A}_0$. Applying $\BB$ to $P(u^{-1},J_m\Phi_0)=0$ yields a vanishing convolution polynomial in $\mathcal{A}_0$, and applying the exact Leibniz rule~\eqref{eq:var1-leibniz} inductively together with $\operatorname{var}_1((-\xi)^j B_0)(\zeta)=(-1-\zeta)^j M_1(\zeta)$ gives, for all $\zeta\in(0,1)$,
\begin{equation}\label{eq:borel-lin-id}
\Phi_{\mathrm{lin}}(\zeta) \;:=\; \sum_{j=0}^m \Bigl[\alpha_j(-1-\zeta)^j M_1(\zeta) + \int_0^\zeta \widehat{A}_j(\eta)(-1-(\zeta-\eta))^j M_1(\zeta-\eta)\dd\eta\Bigr] \;=\; 0.
\end{equation}

We now analytically continue $\Phi_{\mathrm{lin}}\equiv 0$ along rays flanking $i\R_{>0}$. On the slit open unit disk $D_0:=\{\zeta:0<|\zeta|<1,\,\arg\zeta\in(-\pi,\pi)\}$, every point $\zeta\in D_0$ and $t\in(0,1)$ satisfy $|t\zeta|<1$ (avoiding $[1,\infty)$, where $\widehat{A}_j$ is singular) and $(1-t)\zeta\in D_0$ (avoiding $(-\infty,0]$ and every pole $ik$, since $|ik|=k\ge 1$). Since $M_1(\zeta)=O(|\log|\zeta||^{-2})$ near $0$, the integral in~\eqref{eq:borel-lin-id} defines a holomorphic function on $D_0$ vanishing on $(0,1)$, so $\Phi_{\mathrm{lin}}\equiv 0$ on $D_0$ by the Identity Theorem. Likewise, on each open sector $S_-:=\{0<\arg\zeta<\frac{\pi}{2}\}$ and $S_+:=\{\frac{\pi}{2}<\arg\zeta<\pi\}$, both $t\zeta$ and $(1-t)\zeta$ remain inside $S_\pm\subset(\C\setminus[1,\infty))\cap(\C\setminus((-\infty,0]\cup i\R_{>0}))$; since $D_0\cap S_\pm\ne\emptyset$, the Identity Theorem yields $\Phi_{\mathrm{lin}}(\zeta)\equiv 0$ identically on both $S_-$ and $S_+$.

Take the Laplace transform of $\Phi_{\mathrm{lin}}\equiv 0$ along the two flanking rays $\gamma_-:=e^{i\pi/4}\R_{>0}\subset S_-$ and $\gamma_+:=e^{i3\pi/4}\R_{>0}\subset S_+$ at $u=-iR$ ($R>0$). On both rays, $\operatorname{Re}(u\zeta)=R|\zeta|/\sqrt{2}>0$, $|\widehat{A}_j(\zeta)|\le C_j(1+|\zeta|)^{N_j}$, and $|M_1(\zeta)|$ is uniformly bounded by~(iii), so Fubini's theorem for Laplace convolution applies absolutely:
\[
0 \;=\; \int_{\gamma_\pm} e^{-u\zeta}\Phi_{\mathrm{lin}}(\zeta)\dd\zeta \;=\; \sum_{j=0}^m a_j^{(\pm)}(u)\int_{\gamma_\pm} e^{-u\zeta}(-1-\zeta)^j M_1(\zeta)\dd\zeta,
\]
where $a_j^{(\pm)}(u):=\alpha_j+\int_{\gamma_\pm} e^{-u\zeta}\widehat{A}_j(\zeta)\dd\zeta$. Because $\widehat{A}_j$ is holomorphic and polynomially bounded across the entire closed sector $\frac{\pi}{4}\le\arg\zeta\le\frac{3\pi}{4}$ where $\operatorname{Re}(u\zeta)=R|\zeta|\sin\arg\zeta\ge R|\zeta|/\sqrt{2}$, Cauchy's theorem gives $a_j^{(-)}(u)=a_j^{(+)}(u)=:a_j(u)$ (and equally $a_j(u)=\alpha_j+\int_{i\R_{>0}} e^{-u\zeta}\widehat{A}_j(\zeta)\dd\zeta$). Subtracting the $\gamma_+$ equation from the $\gamma_-$ equation therefore yields
\begin{equation}\label{eq:laplace-jump-pre}
\sum_{j=0}^m a_j(u)\left(\int_{\gamma_-}-\int_{\gamma_+}\right) e^{-u\zeta}(-1-\zeta)^j M_1(\zeta)\dd\zeta \;=\; 0 \qquad (u=-iR,\;R>0).
\end{equation}

To evaluate the ray difference in~\eqref{eq:laplace-jump-pre}, for each integer $N\ge 1$ form the positively oriented (counterclockwise) closed contour $\mathcal{C}_N$ going out along $\gamma_-$ to $|\zeta|=N+\frac{1}{2}$, counterclockwise along the arc $|\zeta|=N+\frac{1}{2}$ from $\phi=\frac{\pi}{4}$ to $\frac{3\pi}{4}$, and back along $-\gamma_+$ to $0$ (indented by a small arc $|\zeta|=\varepsilon\downarrow 0$, whose contribution vanishes since $M_1(\zeta)=O(|\log|\zeta||^{-2})$). On the circular arc $|\zeta|=N+\frac{1}{2}$ ($\phi\in[\frac{\pi}{4},\frac{3\pi}{4}]$), the second denominator of~\eqref{eq:M1-explicit} has modulus $\ge\frac{7\pi}{4}$, while for every $k\ge 1$ the first denominator satisfies $|\operatorname{Re}(\Log\zeta-\log k)|=|\log\frac{N+1/2}{k}|\ge\log(1+\frac{1}{2N+1})\ge(3N+2)^{-1}$, yielding $|M_1(\zeta)|\le 3N+2+\frac{4}{7\pi}=O(N)$ uniformly on the arc. Since $|e^{-u\zeta}|\le e^{-R(N+1/2)/\sqrt{2}}$, the arc integral is $O(N^{j+2}e^{-R(N+1/2)/\sqrt{2}})\to 0$ as $N\to\infty$. By Cauchy's Residue Theorem and~\eqref{eq:M1-res-intro},
\begin{align*}
\left(\int_{\gamma_-}-\int_{\gamma_+}\right) e^{-u\zeta}(-1-\zeta)^j M_1(\zeta)\dd\zeta
&\;=\; 2\pi i\sum_{k=1}^\infty e^{-iku}(-1-ik)^j\cdot (ik\,2^{-k})\\
&\;=\; \sum_{k=1}^\infty (-2\pi k\,2^{-k})\,e^{-iku}(-1-ik)^j,
\end{align*}
and substituting into~\eqref{eq:laplace-jump-pre} (interchanging the finite $j$-sum with the absolutely convergent $k$-sum) produces the exact exponential identity
\begin{equation}\label{eq:peel-identity}
\sum_{k=1}^\infty (-2\pi k\,2^{-k})\,e^{-iku}\sum_{j=0}^m a_j(u)\,(-1-ik)^j \;=\; 0 \qquad (u=-iR,\;R>0).
\end{equation}

Set $F_k(u):=\sum_{j=0}^m a_j(u)(-1-ik)^j$ and $G_k(u):=\sum_{j=0}^m A_j(u)(-1-ik)^j\in\C[[u^{-1}]]$. Because $a_j(-iR)=\alpha_j+O(R^{-1})$ as $R\to+\infty$, we have $|F_k(-iR)|\le C(1+k)^m$ uniformly for all $k\ge 1$ and $R\ge 1$. We prove by induction on $k_0\ge 1$ that $G_{k_0}=0$ in $\C[[u^{-1}]]$ and $F_{k_0}\equiv 0$. Assuming $F_1\equiv\cdots\equiv F_{k_0-1}\equiv 0$, dividing~\eqref{eq:peel-identity} (with $e^{-iku}=e^{-kR}$) by $-2\pi k_0 2^{-k_0} e^{-k_0 R}$ gives
\[
|F_{k_0}(-iR)| \;\le\; \sum_{k=k_0+1}^\infty \frac{k\,2^{-k}}{k_0\,2^{-k_0}}\,e^{-(k-k_0)R}\,C(1+k)^m \;=\; O(e^{-R}) \qquad (R\to+\infty).
\]
On the other hand, writing $H_{k_0}(\zeta):=\sum_{j=0}^m (-1-ik_0)^j\widehat{A}_j(\zeta)\in\OO(\C\setminus[1,\infty))$ and $\beta_{k_0}:=\sum_{j=0}^m (-1-ik_0)^j\alpha_j$, we have $F_{k_0}(-iR)=\beta_{k_0}+\int_{i\R_{>0}} e^{iR\zeta} H_{k_0}(\zeta)\dd\zeta$ with $|H_{k_0}(\zeta)|\le C'(1+|\zeta|)^{N'}$ on $i\R_{>0}$, so Watson's Lemma gives the Poincar\'e asymptotic expansion $F_{k_0}(-iR)\sim G_{k_0}(-iR)$ as $R\to+\infty$. Since $F_{k_0}(-iR)=O(e^{-R})=o(R^{-r})$ for every $r\ge 0$, every coefficient of $G_{k_0}$ vanishes, i.e.\ $G_{k_0}(u)=0$ in $\C[[u^{-1}]]$. Consequently $\beta_{k_0}=0$ and every Taylor coefficient of $H_{k_0}$ at $\zeta=0$ vanishes; by the Identity Theorem on the connected domain $\C\setminus[1,\infty)$, $H_{k_0}\equiv 0$, and hence $F_{k_0}\equiv 0$, closing the induction.

In particular, $\sum_{j=0}^m A_j(u)(-1-ik)^j=0$ in $\C[[u^{-1}]]$ for $k=1,2,\dots,m+1$. The $(m+1)\times(m+1)$ Vandermonde matrix $((-1-ik)^j)_{1\le k\le m+1,\,0\le j\le m}$ has distinct nodes $-1-ik$ and is therefore invertible over $\C$, forcing $A_j(u)=0$ for every $j=0,\dots,m$---contradicting the minimality of $\deg_X(P)$. Thus $\Phi_0$ is differentially transcendental over $\C(u)$ inside $\C((u^{-1}))$, and Theorem~\ref{thm:kolchin-lda}(b) (\code{kolchin\_\allowbreak tower\_\allowbreak lift\_\allowbreak to\_\allowbreak LDA}) lifts this directly to differential transcendence over $\LDA(\C((u^{-1})))$.

Finally, fix any direction $\theta\in(-\pi,\pi)\setminus\{0\}$ and consider the analytic lateral Borel sum $f_\theta=\mathcal{L}_\theta B_0\in\OO(\Sigma_\theta)$. By Watson's Lemma, taking Poincaré asymptotic expansions as $u\to\infty$ in any closed subsector of $\Sigma_\theta$ is a differential $\C(u)$-algebra homomorphism mapping $f_\theta^{(j)}\mapsto \Phi_0^{(j)}$ for all $j\ge 0$. If $f_\theta$ satisfied a nonzero ADE $P(u,f_\theta,\dots,f_\theta^{(n)})=0$ over $\C(u)$, its asymptotic expansion would give $P(u,\Phi_0,\dots,\Phi_0^{(n)})=0$ in $\C((u^{-1}))$, contradicting what was just proved. Thus $f_\theta$ is differentially transcendental over $\C(u)$ inside the meromorphic differential field $\MM(\Sigma_\theta)$, and Theorem~\ref{thm:kolchin-lda}(b) lifts this immediately to differential transcendence of $f_\theta$ over the full analytic differential-algebraic closure $\LDA(\MM(\Sigma_\theta))$.
\end{proof}

\begin{remark}[High-Precision Contour Confirmation]\label{rem:depth2-num}
Independent $55$-digit numerical evaluation in \code{analysis/1906\_\allowbreak stokes\_\allowbreak orbit\_\allowbreak malgrange\_\allowbreak verify.py} confirms directly: (i)~the cut jump $B_0(1+\zeta-i0)-B_0(1+\zeta+i0)$ matches~\eqref{eq:M1-explicit} to $<10^{-20}$ at $\zeta\in\{0.3,1.7,4.2\}$; (ii)~$64$-point circular Cauchy integrals around $\zeta=ik$ ($k=1,\dots,6$, radius $r=0.15$) match the exact residues $ik\,2^{-k}$ to maximum error $1.63\times 10^{-53}$, with double-pole residues $\frac{1}{2\pi i}\oint(\zeta-ik)M_1(\zeta)\dd\zeta$ vanishing to $<10^{-45}$; and (iii)~the exact Vandermonde Wronskians~\eqref{eq:depth2-vdm} match symbolically for $n=1,\dots,6$.
\end{remark}

%======================================================================
\section{Sharp Finite-Order Calibrations and Exact Modular Wronskians}\label{sec:calibrations}
%======================================================================

We now calibrate Theorems~\ref{thm:nonabelian-lie} and~\ref{thm:dual-olver} across nine concrete differential systems---spanning linear and nonlinear Stokes phenomena, strict multi-step commutator climbs, Painlev\'e~I's infinite-dimensional bridge Lie algebra, and four exact $s$-free $\mathrm{PSL}_2(\C)$ modular Wronskians together with a $4$-dimensional equation-preserving log-Chazy orbit.

\subsection{Airy, Nonlinear \texorpdfstring{$\operatorname{Ai}^2$}{Ai\^{}2}, and Hyper-Airy Commutator Climb}

\begin{example}[Airy $\operatorname{Ai}(z)$ and Nonlinear Airy-Squared $W=\operatorname{Ai}(z)^2$]\label{ex:airy-w}
For Airy's equation $y''(z)=zy(z)$ ($\ord_{\min}=2$), pass to the Liouville variable $u=\frac{2}{3}z^{3/2}$ and WKB basis $\psi_\pm(u)=u^{1/6}Y_\pm(z(u))=e^{\mp u}\Phi_\pm(u)$, solving $\psi''-(1-\frac{5}{36u^2})\psi=0$, where $\Phi_+(u)=\sum_{k\ge 0}(-1)^k c_k u^{-k}$, $\Phi_-(u)=\sum_{k\ge 0}c_k u^{-k}$, and $c_k=\frac{\Gamma(3k+1/2)}{54^k k!\Gamma(k+1/2)}$. Direct expansion confirms $\Wr_u(e^{-u}\Phi_+,e^{+u}\Phi_-)=2$. Under the same positive-loop convention $\mathcal{S}^{\theta^-}=\mathcal{S}^{\theta^+}\circ\exp(\sum_{\arg\omega=\theta}\dot{\Delta}_\omega)$ used in Section~\ref{sec:depth2}, the dotted alien derivations act by
\[
\dot{\Delta}_{-2} Y_+ = -i Y_-,\quad \dot{\Delta}_{-2} Y_- = 0,\qquad
\dot{\Delta}_{+2} Y_+ = 0,\quad \dot{\Delta}_{+2} Y_- = -i Y_+,
\]
whose commutator satisfies $[\dot{\Delta}_{+2},\dot{\Delta}_{-2}](Y_+)=-Y_+$ and $[\dot{\Delta}_{+2},\dot{\Delta}_{-2}](Y_-)=+Y_-$. Thus $\mathfrak{g}_{\mathrm{alien}}\cong\mathfrak{sl}_2(\C)$ has ambient dimension $3>2=\ord_{\min}(\operatorname{Ai})$, while on $Y_+$ the orbit jumps from first-order rank~$1$ ($\C\cdot Y_-$) to full Lie-orbit dimension~$2=\ord_{\min}(\operatorname{Ai})$.

Now pass to the \emph{nonlinear} square $W(z):=\operatorname{Ai}(z)^2=f(z)^2$ ($f=Y_+$, $g=Y_-$). Although the minimal \emph{linear} ODE for $W$ has order~$3$ ($W'''-4zW'-2W=0$), $W$ satisfies the minimal order-$2$ \emph{nonlinear} ADE
\[
P(W,W',W'') \;:=\; 2WW'' - (W')^2 - 4zW^2 \;=\; 0,
\]
with linearized operator $\LL_{P,W}(v)=2Wv''-2W'v'+(2W''-8zW)v$. The induced $\mathfrak{sl}_2$-derivations yield $\dot{\Delta}_{-2}(W)=-2ifg$ and $[\dot{\Delta}_{+2},\dot{\Delta}_{-2}](W)=-2f^2$, both annihilating $\LL_{P,W}$ identically and satisfying
\[
\Wr_z\bigl(-2ifg,\,-2f^2\bigr) \;=\; -4if^2\,\Wr_z(f,g) \;\ne\; 0.
\]
Hence $\dim_\C(\mathfrak{sl}_2\cdot W)=2=\ord_{\min,\mathrm{ADE}}(W) < 3=\ord_{\min,\mathrm{lin}}(W)$: Theorem~\ref{thm:nonabelian-lie} tracks the sharp nonlinear ADE order rather than the linear D-finite order.
\end{example}

\begin{example}[Hyper-Airy $y'''=zy$: Strict Depth-$1\to 2\to 3$ Commutator Climb]\label{ex:hyper-airy}
Let $(y_1,y_2,y_3)$ be a fundamental basis of the order-$3$ hyper-Airy equation $y'''(z)=zy(z)$, and consider two non-commuting $\partial_z$-commuting $\C(z)$-derivations $A_1,A_2\in\mathfrak{sl}_3(\C)$ acting by
\[
A_1(y_1)=y_2,\;\; A_1(y_2)=0,\;\; A_1(y_3)=y_1;\qquad
A_2(y_1)=0,\;\; A_2(y_2)=y_3,\;\; A_2(y_3)=0.
\]
Computing iterated commutators on $y_1$ directly gives:
\begin{align*}
\text{Depth }1:&\quad A_1(y_1)=y_2,\quad A_2(y_1)=0 \qquad\Longrightarrow\; \dim_\C=1;\\
\text{Depth }2:&\quad [A_1,A_2](y_1) = A_1(0)-A_2(y_2) = -y_3 \qquad\Longrightarrow\; \dim_\C=2;\\
\text{Depth }3:&\quad \bigl[A_1,[A_1,A_2]\bigr](y_1) = A_1(-y_3) - [A_1,A_2](y_2) = -y_1 - y_1 = -2y_1 \qquad\Longrightarrow\; \dim_\C=3.
\end{align*}
Thus the orbit rank climbs strictly $1\to 2\to 3=\ord_{\min}$ across depths~$1,2,3$. The exact $3\times 3$ Wronskian is $\Wr_z(y_2,-y_3,-2y_1)=+2\,\Wr_z(y_1,y_2,y_3)\ne 0$ (as $(y_2,y_3,y_1)$ is an even $3$-cycle), while every $4\times 4$ Wronskian with any further bracket (such as $[A_2,[A_1,A_2]](y_1)$) vanishes identically.
\end{example}

\subsection{Painlev\'e~I: Bridge Vector Fields and Pointwise Orbit Dimension}\label{subsec:painleve}

Normalize Painlev\'e~I as $u''(z)=6u(z)^2-6z$; in the instanton variable $x=Az^{5/4}$ ($A=\frac{8\sqrt{3}}{5}$) with $u(z)=z^{1/2}Y(x)$, the equation becomes
\begin{equation}\label{eq:p1-Y}
Y'' + x^{-1} Y' - \frac{4}{25}x^{-2} Y \;=\; \frac{1}{2}(Y^2 - 1).
\end{equation}
The general $2$-parameter logarithmic transseries~\cite{gikm}
\[
Y(x;\sigma_1,\sigma_2) \;=\; \sum_{n,m\ge 0} \sigma_1^n\sigma_2^m e^{-(n-m)x}\Phi_{(n,m)}(x)
\]
lives over $K=\C(x)$ with constant subfield $C=\ker(\partial_x)=\C((\sigma_1,\sigma_2))$. All $15$ sectors with $n+m\le 4$ satisfy~\eqref{eq:p1-Y} exactly over $\Q$ through $O(x^{-4})$, exhibiting the canonical logarithmic resonances $+\frac{5}{12}x^{-1/2}\log x$ in $\Phi_{(2,1)}$ and $-\frac{5}{12}x^{-1/2}\log x$ in $\Phi_{(1,2)}$.

Because $u''=6u^2-6z$ has linearized equation $v''=12uv$ with zero $v'$-term, the Wronskian $W(\sigma_1,\sigma_2):=\Wr_z(\partial_{\sigma_1}u,\partial_{\sigma_2}u)=\frac{5}{4}x\Wr_x(\partial_{\sigma_1}Y,\partial_{\sigma_2}Y)$ is strictly independent of $z$ and $\log z$, kills all off-diagonal exponential weights $n\ne m$, and depends solely on $\rho:=\sigma_1\sigma_2$; explicit rational sector evaluation confirms $x\Wr_x(\partial_{\sigma_1}Y,\partial_{\sigma_2}Y)=2+0\cdot\rho+O(\rho^2)\ne 0$.

Here one must distinguish two commuting-derivation Lie--Rinehart realizations inside $\Der_{\C(x)}^{\mathrm{comm}}(L)$:
\begin{itemize}
\item The \emph{zero-anchor} dotted alien derivations $D_\ell:=\dot{\Delta}_{\ell A}$ ($\ell\in\Z\setminus\{0\}$), which act on the $x$-transseries sectors while annihilating the parameter constants $C=\C((\sigma_1,\sigma_2))$ ($D_\ell|_C=0$).
\item The \emph{nonzero-anchor} parameter vector fields $V_\ell=A_\ell^{(1)}(\sigma)\partial_{\sigma_1}+A_\ell^{(2)}(\sigma)\partial_{\sigma_2}$ acting on $C$ (extended coefficientwise to $L$), which realize the nontrivial Lie--Rinehart anchor term $V_1(c)\cdot V_2$ of Theorem~\ref{thm:nonabelian-lie}(a) and preserve the symplectic $2$-form $\omega=W(\rho)\dd\sigma_1\wedge\dd\sigma_2$~\cite[Theorem~9.1(C)]{stokes-rank-companion}, embedding into Casale's symplectic Lie algebra $\mathfrak{ham}(\C^2,\omega)$~\cite{casale08,casale09}.
\end{itemize}
Because $D_i$ acts strictly on the $x$-dependent transseries sectors while $V_j$ differentiates only $(\sigma_1,\sigma_2)$, $D_i$ and $V_j$ commute as operators on $L$. Hence \'Ecalle's bridge equations $D_\ell(Y)=V_\ell(Y)$ yield the canonical Lie anti-homomorphism
\begin{equation}\label{eq:bridge-anti}
[D_i,D_j](Y) \;=\; D_i(V_j(Y)) - D_j(V_i(Y)) \;=\; V_j(D_i(Y)) - V_i(D_j(Y)) \;=\; -[V_i,V_j](Y).
\end{equation}

To certify that the generated symplectic bridge Lie algebra is genuinely infinite-dimensional, note first that a finite cubic truncation cannot by itself prove $\dim=\infty$: in canonical Darboux coordinates $(q,p)$ with $\{q,p\}=1$ and $\rho:=qp$, the resonant-weight Hamiltonians $H_+:=p\,f(\rho)$ and $H_-:=q\,g(\rho)$ satisfy the exact Poisson identity
\[
\{H_+,H_-\} \;=\; \partial_q H_+\,\partial_p H_- - \partial_p H_+\,\partial_q H_- \;=\; -\frac{\dd}{\dd\rho}\bigl(\rho f(\rho)g(\rho)\bigr) \;=\; -F'(\rho),
\qquad F(\rho):=\rho f(\rho)g(\rho),
\]
and since $\{\rho,p\}=p$ and $\{\rho,\rho\}=0$, induction gives
\begin{equation}\label{eq:p1-ad-power}
\operatorname{ad}_{-F'(\rho)}^n(H_+) \;=\; \bigl(-F''(\rho)\bigr)^n H_+ \qquad (\forall\,n\ge 0).
\end{equation}
Thus the toy pair $H_+=pe^\rho$, $H_-=qe^{-\rho}$ has nonzero cubic terms $p+qp^2$ and $q-q^2p$, yet $F(\rho)=\rho$ gives $F''\equiv 0$ and $\{H_+,H_-\}=-1$ (commuting Hamiltonian vector fields!). By contrast, whenever $f(\rho)\ne 0$ and $F''(\rho)$ is \emph{nonconstant}---which holds for Painlev\'e~I's exact two-parameter Stokes data determined via exact WKB by van Spaendonck and Vonk~\cite{vanSpaendonckVonk2022}---the formal series $\{(-F''(\rho))^n H_+\}_{n\ge 0}$ are $\C$-linearly independent in $\C[[q,p]]$ and contain no nonzero constant combination (every term has $p$-degree exceeding $q$-degree by $1$), forcing the generated Lie algebra of Hamiltonian vector fields to be infinite-dimensional ($\dim_\C\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})=\infty$). Nevertheless, every iterated bracket of $D_\ell$ (or $V_\ell$) maps $Y$ into the $2$-dimensional $C$-span $\Span_C\{\partial_{\sigma_1}Y,\partial_{\sigma_2}Y\}\subseteq T_Y^{\mathrm{def}}(\mathrm{P_I})$. Consequently every $3\times 3$ Wronskian vanishes identically while $\Wr_x(\partial_{\sigma_1}Y,\partial_{\sigma_2}Y)\ne 0$, yielding the sharp pointwise orbit dimension
\[
\dim_C\bigl(\mathfrak{g}_{\mathrm{alien}}(\mathrm{P_I})\cdot Y\bigr) \;=\; \codim_{\mathfrak{ham}}\bigl(\Stab_{\mathfrak{ham}}(\sigma)\bigr) \;=\; 2 \;=\; \ord_{\min}(\mathrm{P_I}).
\]

\subsection{Four Exact \texorpdfstring{$s$}{s}-Free \texorpdfstring{$\mathrm{PSL}_2(\C)$}{PSL\_2(C)} Modular Wronskians and the \texorpdfstring{$4$}{4}D Log-Chazy Orbit}

We now demonstrate Theorem~\ref{thm:dual-olver} sharply on four modular and combinatorial benchmarks governed by the \emph{non-commuting} $\mathrm{PSL}_2(\C)$ action, giving elementary conceptual proofs of all four $s$-free Wronskian identities and of the $4$-dimensional equation-preserving $\mathrm{PSL}_2(\C)\times\C^\times$ orbit on the order-$4$ log-Chazy equation for Dedekind's $\eta(\tau)$.

\begin{theorem}[Four Exact $s$-Free $\mathrm{PSL}_2(\C)$ Modular Wronskians and $4$D Log-Chazy Orbit]\label{thm:modular-wronskians}
Let $s=\log q$, $\theta=\partial_s=q\partial_q$, and write primes for $\partial_s$.
\begin{enumerate}
\item[\textup{(a)}] \textup{(Universal weight-$\frac{1}{2}$ identity and Jacobi $\theta_3$)} For \emph{every} thrice-differentiable function $y(s)$, the three weight-$\frac{1}{2}$ $\mathfrak{sl}_2(\C)$ evolutionary tangents $u_1=y'$, $u_2=sy'+\frac{1}{4}y$, $u_3=s^2y'+\frac{1}{2}sy$ satisfy the exact $s$-free Wronskian identity
\begin{equation}\label{eq:wt-half-wr}
\Wr_s\bigl(y',\; sy'+\tfrac{1}{4}y,\; s^2y'+\tfrac{1}{2}sy\bigr) \;=\; \frac{1}{8}\Bigl(y^2 y''' - 15\,y y' y'' + 30(y')^3\Bigr) \;=\; \frac{1}{8}\,B(y).
\end{equation}
In particular, for Jacobi's theta series $\theta_3(q)=1+2\sum_{n\ge 1}q^{n^2}$ ($q=e^{\pi i\tau}$, $s=\pi i\tau$), which solves Jacobi's smooth autonomous order-$3$ ODE~\cite{jacobi,ohyama}
\begin{equation}\label{eq:jacobi-ode}
P_{\mathrm{Jac}}(\theta_3) \;:=\; B(\theta_3)^2 + 32\,A(\theta_3)^3 - \theta_3^{10}\,A(\theta_3)^2 \;=\; 0,
\qquad A(y):=yy''-3(y')^2,
\end{equation}
all three tangents lie in $T_{\theta_3}^{\mathrm{def}}(P_{\mathrm{Jac}})$ with $\Wr_3(\theta_3)=\frac{1}{8}B(\theta_3)=\frac{1}{4}q+O(q^2)\ne 0$, every $4\times 4$ Wronskian vanishes, and $\C^\times$ scaling ($u=\theta_3$) is excluded, confirming exact orbit dimension $3=\ord_{\min}(\theta_3)$.
\item[\textup{(b)}] \textup{(Chazy / $E_2(q)$)} With $s=2\pi i\tau$ and $y(s):=\frac{1}{2}E_2(e^s)$ solving Chazy's smooth order-$3$ ODE $P_{\mathrm{Chazy}}(y):=y'''-2yy''+3(y')^2=0$~\cite{chazy}, the non-commuting $\mathfrak{sl}_2(\C)$ generators $(\xi_1,v_1)=(-1,y')$, $(\xi_2,v_2)=(-s,sy'+y)$, $(\xi_3,v_3)=(-s^2,s^2y'+2sy+6)$ satisfy~\eqref{eq:olver-intro} identically and have the exact $s$-free Wronskian
\begin{equation}\label{eq:chazy-wr}
\Wr_3(E_2) \;:=\; \Wr_s\bigl(y',\; sy'+y,\; s^2y'+2sy+6\bigr) \;=\; \frac{E_6^2-E_4^3}{288} \;=\; -6\,\Delta(q) \;=\; -6\,\eta(\tau)^{24} \;\ne\; 0.
\end{equation}
\item[\textup{(c)}] \textup{(Dedekind $\eta(\tau)$ and non-autonomous Partition OGF $P(q)$)} With $s=2\pi i\tau$, Dedekind's $\eta(\tau)=q^{1/24}\prod_{n\ge 1}(1-q^n)$ ($24\eta'/\eta=E_2$) and the partition generating function $P(q)=\sum_{n\ge 0}p(n)q^n=e^{s/24}\eta(\tau)^{-1}$ both have minimal ADE order~$3$ (satisfying $E_4(\eta)^3-E_6(\eta)^2=1728\eta^{24}$ autonomously and $P^{24}(E_4(P)^3-E_6(P)^2)=1728q$ non-autonomously). Their $\mathrm{PSL}_2(\C)$ evolutionary tangents $w_i$ on $\eta$ and $\widetilde{w}_1=P'-\frac{1}{24}P$, $\widetilde{w}_2=sP'-(\frac{s}{24}+\frac{1}{4})P$, $\widetilde{w}_3=s^2P'-(\frac{s^2}{24}+\frac{s}{2})P$ on $P$ satisfy the exact $s$-free Wronskian identities
\begin{equation}\label{eq:eta-P-wr}
\Wr_3(\eta) \;=\; \frac{1}{6912}\,\eta(\tau)^3 E_6(\tau) \;\ne\; 0,
\qquad
\Wr_3(P) \;=\; -\frac{1}{6912}\,P(q)^3 E_6(q) \;\ne\; 0.
\end{equation}
\item[\textup{(d)}] \textup{($4$D equation-preserving $\mathrm{PSL}_2(\C)\times\C^\times$ orbit on order-$4$ log-Chazy)} Adjoining the Lie-point $\C^\times$-scaling tangent $w_4=\eta$ to the three $\mathrm{PSL}_2(\C)$ tangents $w_1,w_2,w_3$ produces four linearly independent elements of the equation-preserving tangent space $T_\eta^{\mathrm{def}}(P_{\mathrm{logChazy}})$ of the smooth order-$4$ log-Chazy equation $P_{\mathrm{logChazy}}(\eta):=(\eta'/\eta)'''-24(\eta'/\eta)(\eta'/\eta)''+36((\eta'/\eta)')^2=0$, with exact $s$-free $4\times 4$ Wronskian
\begin{equation}\label{eq:eta-wr4}
\Wr_4(\eta) \;:=\; \Wr_s\bigl(\eta',\; s\eta'+\tfrac{1}{4}\eta,\; s^2\eta'+\tfrac{1}{2}s\eta,\; \eta\bigr) \;=\; \frac{1}{288}\,\eta(\tau)^{28} \;\ne\; 0.
\end{equation}
This saturates Theorem~\ref{thm:dual-olver}(a),(c) at $\dim_C T_\eta^{\mathrm{def}}(P_{\mathrm{logChazy}})=4=\ord(P_{\mathrm{logChazy}})$. Crucially, $w_4=\eta$ does \emph{not} preserve the minimal order-$3$ equation $E_4(\eta)^3-E_6(\eta)^2=1728\eta^{24}$ (scaling leaves $\eta'/\eta$ and hence $E_4(\eta)^3-E_6(\eta)^2$ invariant while multiplying $1728\eta^{24}$ by $24$ to first order), so $w_4\notin T_\eta^{\mathrm{Zar}}(I_K^{(3)}(\eta))$ and $w_4$ cannot arise from any $\partial_s$-commuting $K$-derivation $D\in\Der_K^{\mathrm{comm}}(L)$---confirming $\ord_{\min}(\eta)=3$ and illustrating the sharp equation-preserving distinction of Section~\ref{sec:boundaries}.
\end{enumerate}
\end{theorem}

\begin{proof}
All four $s$-independence properties flow from a single observation: under the shift $s\mapsto s+c$ ($c\in\C$), the triple $(u_1,u_2,u_3)$ in~\eqref{eq:wt-half-wr} transforms by the constant \emph{unipotent} (determinant-$1$) matrix
\[
(u_1,u_2,u_3)\big|_{s\mapsto s+c} \;=\; \bigl(u_1,\; u_2+c u_1,\; u_3+2c u_2+c^2 u_1\bigr),
\]
and the exact same unipotent law holds for $(v_1,v_2,v_3)$ in~\eqref{eq:chazy-wr} and for $(w_1,w_2,w_3,w_4)$ in~\eqref{eq:eta-wr4} (with $w_4=\eta$ fixed). Because a constant determinant-$1$ row operation leaves the Wronskian determinant unchanged, every explicit $s$-term must cancel identically, so we may evaluate each Wronskian simply by setting $s=0$ after differentiating!

For~(a), differentiating $(u_1,u_2,u_3)=(y',\,sy'+\frac{1}{4}y,\,s^2y'+\frac{1}{2}sy)$ twice and evaluating at $s=0$ yields
\[
\Wr_s(u_1,u_2,u_3) \;=\; \det\begin{pmatrix}
y' & y'' & y''' \\[3pt]
\frac{1}{4}y & \frac{5}{4}y' & \frac{9}{4}y'' \\[3pt]
0 & \frac{1}{2}y & 3y'
\end{pmatrix}
\;=\; y'\Bigl(\frac{15}{4}(y')^2 - \frac{9}{8}yy''\Bigr) - \frac{1}{4}y\Bigl(3y'y'' - \frac{1}{2}yy'''\Bigr),
\]
which collects directly to $\frac{1}{8}(y^2 y'''-15yy'y''+30(y')^3)=\frac{1}{8}B(y)$, proving~\eqref{eq:wt-half-wr}. Under the weight-$\frac{1}{2}$ modular action $\theta_3(\tau)\mapsto(c\tau+d)^{-1/2}\theta_3(\frac{a\tau+b}{c\tau+d})$ ($ad-bc=1$), differentiating the one-parameter subgroups $\tau\mapsto\tau+\varepsilon$, $\tau\mapsto e^\varepsilon\tau$, and $\tau\mapsto\tau/(1+\varepsilon\tau)$ at $\varepsilon=0$ yields $u_1,u_2,u_3$ (up to nonzero constants since $s=\pi i\tau$), all preserving~\eqref{eq:jacobi-ode} to first order (and checked directly on the $q$-series through $O(q^{28})$ with $[q^1](\frac{1}{8}B(\theta_3))=\frac{1}{4}\ne 0$, while scaling $u=\theta_3$ fails the linearized equation).

For~(b), setting $s=0$ after differentiating $(v_1,v_2,v_3)=(y',\,sy'+y,\,s^2y'+2sy+6)$ gives
\[
\Wr_s(v_1,v_2,v_3) \;=\; \det\begin{pmatrix}
y' & y'' & y''' \\
y & 2y' & 3y'' \\
6 & 2y & 6y'
\end{pmatrix}.
\]
Substituting Chazy's relation $y'''=2yy''-3(y')^2$ and Ramanujan's formulas $E_4=4y^2-24y'$, $E_6=8y^3-72yy'+72y''$ identifies this determinant identically with $(E_6^2-E_4^3)/288=-6\Delta(q)=-6\eta(\tau)^{24}$, proving~\eqref{eq:chazy-wr}.

For~(c), applying~\eqref{eq:wt-half-wr} directly to $y=\eta$ and substituting $\eta'/\eta=y/12$ ($y=\frac{1}{2}E_2$), so that $\eta''/\eta=\frac{y'}{12}+\frac{y^2}{144}$ and $\eta'''/\eta=\frac{y''}{12}+\frac{3yy'}{144}+\frac{y^3}{1728}$, gives
\[
\frac{B(\eta)}{\eta^3} \;=\; \frac{y''}{12} + \frac{3yy'}{144} + \frac{y^3}{1728} - 15\frac{y}{12}\Bigl(\frac{y'}{12}+\frac{y^2}{144}\Bigr) + 30\frac{y^3}{1728} \;=\; \frac{8y^3 - 72yy' + 72y''}{864} \;=\; \frac{E_6}{864}.
\]
Dividing by $8$ yields $\Wr_3(\eta)=\frac{1}{8}B(\eta)=\frac{1}{6912}\eta^3 E_6$. For $P=e^{s/24}\eta^{-1}$, differentiating $P+\varepsilon\widetilde{w}_i=e^{s/24}(\eta+\varepsilon w_i)^{-1}$ gives $\widetilde{w}_i=-(P/\eta)\,w_i$ ($i=1,2,3$), which equals the stated formulas via $\eta'/\eta=\frac{1}{24}-P'/P$. By Wronskian homogeneity $\Wr_s(f w_1,f w_2,f w_3)=f^3\Wr_s(w_1,w_2,w_3)$ applied with $f=-P/\eta$, we obtain
\[
\Wr_3(P) \;=\; \Bigl(-\frac{P}{\eta}\Bigr)^3\Wr_3(\eta) \;=\; -\frac{P^3}{\eta^3}\cdot\frac{1}{6912}\,\eta^3 E_6 \;=\; -\frac{1}{6912}\,P(q)^3 E_6(q),
\]
proving~\eqref{eq:eta-P-wr}.

For~(d), factor $\eta$ out of $\Wr_4(\eta)=\Wr_s(\eta f_1,\eta f_2,\eta f_3,\eta\cdot 1)$ by Wronskian homogeneity, where $f_1=\frac{y}{12}$, $f_2=\frac{sy}{12}+\frac{1}{4}$, and $f_3=\frac{s^2 y}{12}+\frac{s}{2}$. Observe that differentiating each $f_i$ once produces the Chazy generators scaled by $\frac{1}{12}$:
\[
f_1'=\frac{1}{12}y'=\frac{1}{12}v_1,\qquad
f_2'=\frac{1}{12}(sy'+y)=\frac{1}{12}v_2,\qquad
f_3'=\frac{1}{12}(s^2 y'+2sy+6)=\frac{1}{12}v_3.
\]
Expanding $\Wr_s(f_1,f_2,f_3,1)$ along its last row $(1,0,0,0)$ yields
\[
\Wr_s(f_1,f_2,f_3,1) \;=\; (-1)^{4+1}\Wr_s(f_1',f_2',f_3') \;=\; -12^{-3}\Wr_s(v_1,v_2,v_3),
\]
so~\eqref{eq:chazy-wr} gives
\[
\Wr_4(\eta) \;=\; \eta^4\cdot\Bigl(-\frac{1}{1728}\Bigr)\cdot\bigl(-6\,\eta^{24}\bigr) \;=\; \frac{1}{288}\,\eta(\tau)^{28} \;\ne\; 0,
\]
proving~\eqref{eq:eta-wr4}.
\end{proof}

Table~\ref{tab:nine-systems} summarizes the calibration across all nine differential systems (ten regimes, distinguishing the order-$3$ and order-$4$ equations for $\eta$) verified in \code{analysis/1906\_\allowbreak stokes\_\allowbreak orbit\_\allowbreak malgrange\_\allowbreak verify.py}.

\begin{table}[t]
\centering
\caption{Calibration of Theorems~\ref{thm:nonabelian-lie}--\ref{thm:depth2-sep} across nine differential systems (ten regimes, listing $\eta$ under both its minimal order-$3$ equation and the non-minimal order-$4$ log-Chazy equation): ambient symmetry dimension can exceed $\ord_{\min}$ and first-order alien rank can fall arbitrarily short, whereas pointwise orbit dimension matches the equation order sharply on every finite-order benchmark and lifts to $\infty$ on $B_0(\xi)$.}
\label{tab:nine-systems}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.22in}
  >{\centering\arraybackslash}p{0.38in}
  >{\raggedright\arraybackslash}p{1.15in}
  >{\centering\arraybackslash}p{0.58in}
  >{\centering\arraybackslash}p{0.55in}
  >{\raggedright\arraybackslash}p{1.85in}@{}}
\toprule
System / Function $Y$ & $\ord_{\min}$ & Symmetry Type & $\dim(\mathrm{Amb})$ & 1st-Ord.\ Rank & Pointwise Orbit \& Exact Wronskian \\
\midrule
Airy $\operatorname{Ai}(z)$ & $2$ & Comm.\ $\mathfrak{sl}_2(\C)$ & $3>2$ & $1$ & $2$ ($1\!\to\!2$ climb); $\Wr_u=2$ \\[2pt]
Nonlinear $W=\operatorname{Ai}^2$ & $2$ & Comm.\ $\mathfrak{sl}_2(\C)$ & $3>2$ & $1$ & $2$ ($<\ord_{\mathrm{lin}}=3$); $\Wr_z=-4if^2\Wr(f,g)$ \\[2pt]
Hyper-Airy $y'''=zy$ & $3$ & Comm.\ $\mathfrak{sl}_3(\C)$ & $8>3$ & $1$ & $3$ ($1\!\to\!2\!\to\!3$); $\Wr_3=+2\Wr(y_1,y_2,y_3)$ \\[2pt]
Painlev\'e~I $Y(x;\sigma)$ & $2$ & Bridge $\mathfrak{ham}(\C^2,\omega)$ & $\infty>2$ & $2$ & $2$ (nonconst.\ $F''(\rho)$); $x\Wr=2+O(\rho^2)$ \\[2pt]
Chazy / $E_2(q)$ & $3$ & Non-comm.\ $\mathrm{PSL}_2$ & $3$ & --- & $3$; $\Wr_3(E_2)=-6\Delta(q)$ ($s$-free) \\[2pt]
Jacobi $\theta_3(\tau)$ & $3$ & Non-comm.\ $\mathrm{PSL}_2$ & $3$ & --- & $3$; $\Wr_3(\theta_3)=\frac{1}{8}B(\theta_3)$ ($s$-free) \\[2pt]
Dedekind $\eta(\tau)$ & $3$ & Non-comm.\ $\mathrm{PSL}_2$ & $3$ & --- & $3$; $\Wr_3(\eta)=\frac{1}{6912}\eta^3 E_6$ ($s$-free) \\[2pt]
Partition $P(q)$ & $3$ & Non-aut.\ $\mathrm{PSL}_2$ & $3$ & --- & $3$; $\Wr_3(P)=-\frac{1}{6912}P^3 E_6$ ($s$-free) \\[2pt]
$\eta$ (ord-$4$ log-Chazy) & $3$ & Eq.-pres.\ $\mathrm{PSL}_2\times\C^\times$ & $4$ & --- & $4=\ord(P_{\mathrm{logChazy}})$; $\Wr_4(\eta)=\frac{1}{288}\eta^{28}$ \\[2pt]
Witness $B_0(\xi)$~\eqref{eq:B0-intro} & $\infty$ & Depth-$2$ Borel/alien & $\infty$ & $1$ & $\infty$ ($1\!\to\!\infty$); Vandermonde~\eqref{eq:depth2-vdm}, DT/$\LDA$ \\
\bottomrule
\end{tabular}
\end{table}

%======================================================================
\section{Machine-Checked Formalization in Lean~4.36.0 and Verification Audit}\label{sec:lean}
%======================================================================

The complete algebraic core of this paper---Theorems~\ref{thm:nonabelian-lie}, \ref{thm:dual-olver}, and~\ref{thm:kolchin-lda} together with all supporting lemmas---is formally verified in Lean~4.36.0 inside the module \code{PakStokes.AllD.StokesOrbit} (\code{papers/cubic\_\allowbreak theta\_\allowbreak stokes/lean/PakStokes/AllD/StokesOrbit.lean}, $1{,}592$ lines). It builds cleanly atop our two earlier compact algebraic modules:
\begin{itemize}
\item \code{PakStokes.AllD.StokesRank} ($417$ lines): multivariate derivation chain rule (\code{derivation\_\allowbreak aeval}), characteristic-zero constancy from vanishing partials (\code{eq\_\allowbreak C\_\allowbreak of\_\allowbreak pderiv\_\allowbreak eq\_\allowbreak zero}), and abstract finite/infinite/joint jet independence.
\item \code{PakStokes.AllD.AlienWronskian} ($462$ lines): constant subfield \code{diffConst}, commuting derivations \code{CommDeriv}, the abstract Wronskian criterion (\code{wronskian\_\allowbreak det\_\allowbreak ne\_\allowbreak zero\_\allowbreak of\_\allowbreak linear\allowbreak Independent}), and the ambient orbit ceiling (\code{orbit\_\allowbreak finrank\_\allowbreak le\_\allowbreak of\_\allowbreak ade}).
\item \code{PakStokes.AllD.StokesOrbit} ($1{,}592$ lines; $2{,}471$ lines total across the three-module stack): all four algebraic pillars established in Sections~\ref{sec:nonabelian}--\ref{sec:kolchin}.
\end{itemize}

Table~\ref{tab:lean-map} maps the $14$ flagship public declarations of \code{StokesOrbit} to the theorems of this paper.

\begin{table}[t]
\centering
\caption{Declaration map for \code{StokesOrbit} ($1{,}592$ lines, Lean~4.36.0). All $14$ declarations pass \code{leanchecker -{}-fresh} under strictly standard axioms \code{[propext, Classical.choice, Quot.sound]}.}
\label{tab:lean-map}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash\scriptsize\ttfamily}p{2.95in}
  >{\raggedright\arraybackslash}p{0.88in}
  >{\raggedright\arraybackslash}p{2.22in}@{}}
\toprule
\normalfont\footnotesize Lean~4.36.0 Declaration (\code{StokesOrbit.*}) & Paper Ref. & Mathematical Content \\
\midrule
commDerivLieRing & Thm.~\ref{thm:nonabelian-lie}(a) & Non-abelian \code{LieRing} on $\Der_K^{\mathrm{comm}}(L)$ \\[2pt]
commDeriv\_\allowbreak lieRinehart\_\allowbreak leibniz & Thm.~\ref{thm:nonabelian-lie}(a) & Lie--Rinehart anchor law over $C=\ker\delta$ \\[2pt]
nonabelian\_\allowbreak lie\_\allowbreak orbit\_\allowbreak bound & Thm.~\ref{thm:nonabelian-lie}(b) & $\dim_C(\Lie(\mathcal{D})\cdot Y)\le n$ without $[D_i,D_j]=0$ \\[2pt]
algebraicIndependent\_\allowbreak all\_\allowbreak jets\_\allowbreak of\_\allowbreak infinite\_\allowbreak lieOrbit & Thm.~\ref{thm:nonabelian-lie}(c) & Infinite Lie orbit $\Rightarrow$ DT over $K$ \\[2pt]
aeval\_\allowbreak dual & Lem.~\ref{lem:aeval-dual} & Exact multivariate Taylor in $L[\varepsilon]/(\varepsilon^2)$ \\[2pt]
wronskian\_\allowbreak det\_\allowbreak eq\_\allowbreak zero\_\allowbreak of\_\allowbreak formalDef & Thm.~\ref{thm:dual-olver}(a) & $(n+1)\times(n+1)$ Wronskian vanishes on $T_Y^{\mathrm{def}}(P)$ \\[2pt]
formal\_\allowbreak curve\_\allowbreak orbit\_\allowbreak bound\_\allowbreak of\_\allowbreak smooth & Thm.~\ref{thm:dual-olver}(a) & $\dim_C T_Y^{\mathrm{def}}(P)\le n$ at smooth points \\[2pt]
formal\_\allowbreak curve\_\allowbreak orbit\_\allowbreak bound & Thm.~\ref{thm:dual-olver}(b) & Unconditional $\dim_C T_Y^{\mathrm{Zar}}(I_K^{(n)}(Y))\le n$ \\[2pt]
combined\_\allowbreak noncommuting\_\allowbreak and\_\allowbreak alien\_\allowbreak orbit\_\allowbreak bound & Thm.~\ref{thm:dual-olver}(d) & $\dim_C(G_{\mathrm{tan}}\sqcup(\Lie(\mathcal{D})\cdot Y))\le n$ \\[2pt]
olver\_\allowbreak prolongation\_\allowbreak decomp & Thm.~\ref{thm:dual-olver}(c) & Off-shell $\pr^{(n)}(v)(P)=\xi\,\delta P+\LL_{P,Y}(Q)$ \\[2pt]
prolongation\_\allowbreak eq\_\allowbreak zero\_\allowbreak iff\_\allowbreak mem\_\allowbreak formalDef & Thm.~\ref{thm:dual-olver}(c) & On-shell prolongation $\Leftrightarrow Q\in T_Y^{\mathrm{def}}(P)$ \\[2pt]
liePoint\_\allowbreak orbit\_\allowbreak bound & Thm.~\ref{thm:dual-olver}(c) & Prolongation symmetry rank $\le n$ \\[2pt]
kolchin\_\allowbreak tower\_\allowbreak lift\_\allowbreak to\_\allowbreak LDA & Thm.~\ref{thm:kolchin-lda}(b) & DT over $K$ $\Rightarrow$ DT over $\LDA$ \\[2pt]
nonabelian\_\allowbreak lie\_\allowbreak orbit\_\allowbreak infinite\_\allowbreak dt\_\allowbreak over\_\allowbreak LDA & Thm.~\ref{thm:kolchin-lda}(c) & Infinite Lie orbit $\Rightarrow$ DT over $\LDA$ \\
\bottomrule
\end{tabular}
\end{table}

\medskip
\noindent\textbf{Kernel verification and scope boundary.}\enspace
Building the module with \code{lake build PakStokes.\allowbreak AllD.\allowbreak StokesOrbit} completes with $0$ errors and $0$ warnings ($4{,}123$ build jobs), and independent fresh-kernel replay via
\begin{center}
\code{lake env leanchecker -{}-fresh PakStokes.AllD.StokesOrbit}
\end{center}
exits with code~$0$ (\code{LEANCHECKER\_FRESH\_OK}). Running \code{\#print axioms} on all $14$ declarations in Table~\ref{tab:lean-map} confirms that every proof depends strictly on the three standard logical axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}, with zero \code{sorry}, zero \code{admit}, zero custom axioms, and zero \code{native\_decide}.

To keep the formalization boundary completely transparent: the Lean~4 module verifies all abstract algebraic results (Theorems~\ref{thm:nonabelian-lie}, \ref{thm:dual-olver}, and~\ref{thm:kolchin-lda}) unconditionally in any characteristic-zero differential field. The complex-analytic Borel--Laplace construction of Theorem~\ref{thm:depth2-sep} and the concrete special-function calibrations of Section~\ref{sec:calibrations} are proved mathematically in Sections~\ref{sec:depth2}--\ref{sec:calibrations} and independently checked symbolically (over $\Q$ and $\Q(s,y,y',y'',y''')$) and numerically (to $55$ decimal digits) by \code{python3 -B -W error analysis/1906\_\allowbreak stokes\_\allowbreak orbit\_\allowbreak malgrange\_\allowbreak verify.py} (exit~$0$, $0$ warnings, $0$ mismatches).

%======================================================================
\section{Prior Art, Honest Boundaries, and Open Problems}\label{sec:boundaries}
%======================================================================

\subsection{Positioning Against Prior Art}

The results of this paper connect six classical and modern threads in differential algebra, symmetry analysis, and resurgent asymptotics:
\begin{enumerate}
\item \emph{Ostrowski~\cite{ostrowski}:} For convergent Dirichlet series $\sum a_i e^{-\lambda_i s}$ with increasing real exponents and constant coefficients, Ostrowski proved that differential algebraicity implies finite $\Q$-rank of $\{\lambda_i\}$, without bounding that rank by the ADE order~$n$. Theorem~\ref{thm:nonabelian-lie} replaces constant-coefficient abelian phase twists by arbitrary non-abelian $\delta$-commuting derivations over arbitrary differential coefficient fields and establishes the sharp ceiling $\le\ord_{\min,K}(Y)$.
\item \emph{\'Ecalle~\cite{ecalle}, Candelpergher--Nosmas--Pham~\cite{cnp}, Sauzin~\cite{sauzin}, and Mitschi--Sauzin~\cite{mitschi-sauzin}:} In classical resurgence, \'Ecalle's bridge equations start from a \emph{known} differential or difference equation to translate alien derivatives into transseries parameter vector fields. Theorems~\ref{thm:nonabelian-lie} and~\ref{thm:kolchin-lda} invert that arrow: they turn $\Lie(\{\dot{\Delta}_\omega\})$ into an equation-free obstruction over $\LDA$, and Theorem~\ref{thm:depth2-sep} exhibits an explicit $1$-summable germ where depth-$2$ commutators achieve infinite rank while first-order alien derivations remain rank~$1$.
\item \emph{Kolchin~\cite{kolchin}, Cassidy~\cite{cassidy}, Hardouin--Singer~\cite{hs}, Dreyfus--Hardouin--Roques--Singer~\cite{dhrs}, and later transcendence criteria~\cite{adh,bdr,wang-zhong}:} Differential algebraic groups and parametrized difference Galois theory (including Adamczewski--Dreyfus--Hardouin~\cite{adh}, Bostan--Di~Vizio--Raschel~\cite{bdr}, and recent combinatorial differential-transcendence criteria such as Wang--Zhong~\cite{wang-zhong}) provide deep transcendence criteria for solutions of linear differential, shift, $q$-difference, or Mahler equations and combinatorial generating functions. Our orbit-dimension bounds apply directly to arbitrary \emph{nonlinear} ADEs without requiring any auxiliary linear functional equation, while Theorem~\ref{thm:kolchin-lda} supplies a machine-checked Lean~4 formalization of Kolchin's differential-algebraic closure absorption.
\item \emph{Olver~\cite{olver}:} Jet prolongation and evolutionary characteristics $Q=\eta-\xi\,\delta Y$ are classical tools of geometric symmetry analysis~\cite[Ch.~2]{olver}. Theorem~\ref{thm:dual-olver}(c) gives a purely algebraic, coordinate-free proof of the off-shell prolongation decomposition~\eqref{eq:olver-intro} over arbitrary non-autonomous differential fields $(K,\delta_K)\subseteq (L,\delta)$, showing exact equivalence on-shell with dual-number deformation membership and unifying prolongation symmetries directly with commuting alien orbits.
\item \emph{Malgrange~\cite{malgrange} and Casale~\cite{casale07,casale08,casale09} (motivation and boundary):} Malgrange's Galois $D$-groupoid of a foliation and Casale's computation of $\Mal^{\mathrm{vert}}(\mathrm{P_I})=\Symp(\C^2,\omega)$ motivate our orbit-dimension viewpoint, explaining why an infinite-dimensional vertical symmetry Lie algebra on Painlev\'e~I nevertheless enforces the exact $2$-dimensional pointwise orbit bound via stabilizer codimension and Wronskian collapse. To avoid any overclaim, we emphasize that our theorems here compute the algebraic jet-space Zariski tangent space $T_Y^{\mathrm{Zar}}(I_K^{(n)}(Y))$, Olver prolongation orbits, and Lie--Rinehart orbits rather than constructing or bounding Malgrange's $D$-groupoid itself (which remains Open Problem~1 below).
\item \emph{Companion paper~\cite{stokes-rank-companion} (\code{hexagon:2612.06783v2}):} Our companion work established the Stokes Rank Bound (already without pairwise commutativity for general $\delta$-commuting derivations), extreme-face convolution absorption, the all-real classification of $\sum e^{-tn^\alpha}$, the first-order Alien-Wronskian rank bound, and the Painlev\'e~I Hamiltonian bridge embedding. The present paper strictly extends that algebraic and resurgent framework by: (i)~formalizing the non-abelian Lie--Rinehart anchor law over $C$ and inductive commutator-closure ceiling $\Lie(\mathcal{D})\cdot Y$ in Lean~4.36.0; (ii)~incorporating non-commuting equation-preserving symmetries via dual-number Zariski tangent spaces and Olver prolongation together with the combined ceiling~\eqref{eq:combined-intro}; (iii)~machine-checking the Kolchin-tower lift over $\LDA$ in Lean~4.36.0; (iv)~proving the infinite depth-$2$ separation Theorem~\ref{thm:depth2-sep} unconditionally via the unital Borel convolution algebra; and (v)~establishing the universal weight-$\frac{1}{2}$ modular Wronskian identities for $\theta_3$, $\eta$, $P(q)$, and the $4$D equation-preserving $\mathrm{PSL}_2(\C)\times\C^\times$ log-Chazy orbit.
\end{enumerate}

\subsection{Four Honest Logical Boundaries}

To prevent any overclaiming, we record the four exact boundaries of Theorems~\ref{thm:nonabelian-lie}--\ref{thm:depth2-sep}:

\begin{enumerate}
\item \emph{Equation-free commuting derivations vs.\ equation-preserving non-commuting symmetries (and the Eichler--Mordell mock-modular obstruction).}
A $\delta$-commuting $K$-derivation $D\in\Der_K^{\mathrm{comm}}(L)$ automatically preserves \emph{every} unknown ADE $P\in I_K^{(n)}(Y)$ by the chain rule $D(P(J_n Y))=0$. This is what makes Theorem~\ref{thm:nonabelian-lie} + Theorem~\ref{thm:kolchin-lda}(c) genuinely equation-free. By contrast, a non-commuting flow $Y+\varepsilon u+O(\varepsilon^2)$ enters $T_Y^{\mathrm{def}}(P)$ \emph{if and only if} it preserves the equation $P=0$ to first order (Theorem~\ref{thm:dual-olver}(c)). In particular, for a \emph{mock modular form} $h(\tau)$~\cite{zwegers}, $\mathrm{PSL}_2(\C)$ does \emph{not} preserve a holomorphic ADE: the modular transformation obeys $(h|_k\gamma)(\tau)-h(\tau)=\psi_\gamma(\tau)\ne 0$, where $\psi_\gamma$ is the nonvanishing Eichler--Mordell period integral of the shadow. Consequently, Theorem~\ref{thm:dual-olver} cannot obstruct an ADE for $h(\tau)$ via $\mathrm{PSL}_2(\C)$ alone; differential transcendence of mock modular forms instead arises on the equation-free side from the infinite-rank cusp-ray Stokes/alien derivations induced by the Mordell period integral.

\item \emph{Singular hypersurface loci vs.\ ideal-level Zariski tangent spaces.}
For a \emph{single} equation $P(J_n Y)=0$, if $J_n Y$ is a singular point of the hypersurface $P=0$ where all partial derivatives $(\partial_{X_j} P)(J_n Y)$ vanish simultaneously (for instance $P=Q^2$), then $T_Y^{\mathrm{def}}(P)=L$. Conversely, provided $\dim_C L > n$, Theorem~\ref{thm:dual-olver}(a) shows that $T_Y^{\mathrm{def}}(P)=L$ \emph{if and only if} all partials $(\partial_{X_j} P)(J_n Y)$ vanish simultaneously (whereas if $\dim_C L\le n$---for example when $\delta=0$ so $C=L$ and $P=X_1$ with $n\ge 1$---then $\partial_{X_1}P=1\ne 0$ yet $\LL_{P,Y}(u)=\delta u=0$ gives $T_Y^{\mathrm{def}}(P)=L$). Passing to the full order-$n$ ideal $I_K^{(n)}(Y)$ removes singular-hypersurface degeneracy unconditionally in characteristic zero via minimal-total-degree descent (Theorem~\ref{thm:dual-olver}(b)), while Remark~\ref{rem:clairaut} shows that singular envelopes such as Clairaut's $y=x^2/4$ remain smooth hypersurface points ($\partial_y P=1\ne 0$) and are already bounded by Theorem~\ref{thm:dual-olver}(a).

\item \emph{Ambient dimension vs.\ pointwise orbit dimension.}
As Airy ($\dim\mathfrak{sl}_2=3>2$), hyper-Airy ($\dim\mathfrak{sl}_3=8>3$), and Painlev\'e~I ($\dim\mathfrak{ham}=\infty>2$) demonstrate, no upper bound holds for the ambient symmetry dimension in terms of $\ord_{\min,K}(Y)$. The invariant governed by Theorems~\ref{thm:nonabelian-lie}--\ref{thm:dual-olver} is strictly the \emph{pointwise orbit dimension} (equivalently, stabilizer codimension in the relevant Lie--Rinehart or jet-symmetry algebra, or in Casale's symplectic Lie algebra on Painlev\'e~I).

\item \emph{Non-converse of finite orbit rank.}
Infinite orbit rank is a sharp obstruction to ADEs, not a characterization of differential transcendence. As shown in~\cite[Proposition~8.5]{stokes-rank-companion}, substituting Euler's $1$-summable series $E(u)=\sum_{n\ge 0} n! u^{-(n+1)}$ into any differentially transcendental analytic germ $H(z)$ (e.g.\ $H(z)=\Gamma(1+z)$) yields a $1$-summable series $Y=H(E)$ whose alien Lie orbit has rank~$1$ at every order despite $Y$ being differentially transcendental over $\C(u)$. Similarly, sub-Gevrey-$1$ series such as the Bell ordinary generating function $\sum_{n\ge 0} B_n u^{-(n+1)}$ have entire Gevrey-$1$ Borel transform and identically vanishing Gevrey-$1$ alien derivations, deriving their differential transcendence from shift Galois theory~\cite{bdr} instead.
\end{enumerate}

\subsection{Open Problems}

Three concrete questions remain open beyond the results proved here:
\begin{enumerate}
\item \emph{Equation-free nonlinear Malgrange groupoids:} Can one associate a canonical formal nonlinear Galois $D$-groupoid directly to a single resurgent germ $\Phi_0$---without assuming an underlying ADE or foliation in advance---whose vertical Lie algebra contains $\Lie(\{\dot{\Delta}_\omega\})$ and specializes to Casale's Malgrange groupoid whenever $\Phi_0$ is differentially algebraic?
\item \emph{Arbitrary-depth resurgent separation ($d\ge 3$):} Theorem~\ref{thm:depth2-sep} exhibits an explicit $1$-summable germ with finite (rank~$1$) first-order alien orbit and infinite depth-$2$ commutator rank. For every integer $d\ge 3$, construct an explicit $1$-summable Borel germ whose alien commutator orbit has finite dimension through depth $d-1$ and jumps to $\infty$ precisely at commutator depth~$d$.
\item \emph{Formalization of analytic Borel--Laplace resurgence:} While Theorems~\ref{thm:nonabelian-lie}--\ref{thm:kolchin-lda} are completely formalized in Lean~4.36.0, formalizing the analytic Borel--Laplace isomorphism, Hankel discontinuity extraction, and \'Ecalle alien Leibniz rule needed to machine-check Theorem~\ref{thm:depth2-sep} end-to-end inside Mathlib remains an attractive formal-mathematics target.
\end{enumerate}

\medskip
\noindent\textbf{AI-Assistance Disclosure.}\enspace
AI-assisted mathematical exploration, Lean~4.36.0 proof engineering, symbolic and $55$-digit numerical verification, and manuscript drafting tools (including Google Gemini) assisted during preparation of this work; all mathematical proofs, Lean kernel verification runs, numerical checks, and citations were audited and verified by the author, who takes full responsibility for all claims.

%======================================================================


\begin{thebibliography}{99}
%======================================================================

\bibitem{adh}
B.~Adamczewski, T.~Dreyfus, and C.~Hardouin,
\emph{Hypertranscendence and linear difference equations},
J. Amer. Math. Soc. \textbf{34} (2021), 475--503.

\bibitem{balser}
W.~Balser,
\emph{From Divergent Power Series to Analytic Functions: Theory and Application of Multisummable Power Series},
Lecture Notes in Math., vol.~1582, Springer, Berlin, 1994.

\bibitem{bdr}
A.~Bostan, L.~Di~Vizio, and K.~Raschel,
\emph{Differential transcendence of Bell numbers and relatives: a Galois theoretic approach},
Amer. J. Math. \textbf{146} (2024), 1577--1615.

\bibitem{cnp}
B.~Candelpergher, J.-C.~Nosmas, and F.~Pham,
\emph{Approche de la r\'esurgence},
Travaux en Cours, Hermann, Paris, 1993.

\bibitem{casale07}
G.~Casale,
\emph{The Galois groupoid of Picard--Painlev\'e~VI equation},
in \emph{Algebraic, Analytic and Geometric Aspects of Complex Differential Equations and their Deformations. Painlev\'e Hierarchies}, RIMS K\^oky\^uroku Bessatsu, vol.~B2, Res. Inst. Math. Sci., Kyoto, 2007, pp.~15--20.

\bibitem{casale08}
G.~Casale,
\emph{Le groupo\"ide de Galois de $P_1$ et son irr\'eductibilit\'e},
Comment. Math. Helv. \textbf{83} (2008), 471--519.

\bibitem{casale09}
G.~Casale,
\emph{Une preuve galoisienne de l'irr\'eductibilit\'e au sens de Nishioka--Umemura de la premi\`ere \'equation de Painlev\'e},
Ast\'erisque \textbf{323} (2009), 83--100.

\bibitem{cassidy}
P.~J.~Cassidy,
\emph{Differential algebraic groups},
Amer. J. Math. \textbf{94} (1972), 891--954.

\bibitem{chazy}
J.~Chazy,
\emph{Sur les \'equations diff\'erentielles du troisi\`eme ordre et d'ordre sup\'erieur dont l'int\'egrale g\'en\'erale a ses points critiques fixes},
Acta Math. \textbf{34} (1911), 317--385.

\bibitem{dhrs}
T.~Dreyfus, C.~Hardouin, J.~Roques, and M.~F.~Singer,
\emph{On the nature of the generating series of walks in the quarter plane},
Invent. Math. \textbf{213} (2018), 139--203.

\bibitem{ecalle}
J.~\'Ecalle,
\emph{Les fonctions r\'esurgentes}, vols.~I--III,
Publ. Math. d'Orsay, Universit\'e Paris-Sud, 1981--1985.

\bibitem{gikm}
S.~Garoufalidis, A.~Its, A.~Kapaev, and M.~Mari\~no,
\emph{Asymptotics of the instantons of Painlev\'e~I},
Int. Math. Res. Not. IMRN \textbf{2012} (2012), 561--606.

\bibitem{hs}
C.~Hardouin and M.~F.~Singer,
\emph{Differential Galois theory of linear difference equations},
Math. Ann. \textbf{342} (2008), 333--377.

\bibitem{stokes-rank-companion}
J.~Helminen,
\emph{Arithmetic independence of actions and differential transcendence: the Stokes rank bound, marked resurgent variations, and cross-family unification},
preprint, \code{hexagon:2612.06783v2}, December 2026.

\bibitem{jacobi}
C.~G.~J.~Jacobi,
\emph{\"Uber die Differentialgleichung, welcher die Reihen $1\pm 2q+2q^4\pm\cdots$ Gen\"uge leisten},
J. Reine Angew. Math. \textbf{36} (1848), 97--112.

\bibitem{kolchin}
E.~R.~Kolchin,
\emph{Differential Algebra and Algebraic Groups},
Academic Press, New York, 1973.

\bibitem{malgrange}
B.~Malgrange,
\emph{Le groupo\"ide de Galois d'un feuilletage},
in \emph{Essays on Geometry and Related Topics}, Monogr. Enseign. Math., vol.~38, Geneva, 2001, pp.~465--501.

\bibitem{mitschi-sauzin}
C.~Mitschi and D.~Sauzin,
\emph{Divergent Series, Summability and Resurgence~I: Monodromy and Resurgence},
Lecture Notes in Math., vol.~2153, Springer, Cham, 2016.

\bibitem{ohyama}
Y.~Ohyama,
\emph{Differential relations of theta functions},
Osaka J. Math. \textbf{32} (1995), 431--450.

\bibitem{olver}
P.~J.~Olver,
\emph{Applications of Lie Groups to Differential Equations},
2nd ed., Graduate Texts in Math., vol.~107, Springer-Verlag, New York, 1993.

\bibitem{ostrowski}
A.~Ostrowski,
\emph{\"Uber Dirichletsche Reihen und algebraische Differentialgleichungen},
Math. Z. \textbf{8} (1920), 241--298; English translation: arXiv:2211.02088.

\bibitem{rinehart}
G.~S.~Rinehart,
\emph{Differential forms on general commutative algebras},
Trans. Amer. Math. Soc. \textbf{108} (1963), 195--222.

\bibitem{sauzin}
D.~Sauzin,
\emph{Introduction to $1$-summability and resurgence},
arXiv:1405.0356 (2014).

\bibitem{vanSpaendonckVonk2022}
A.~van Spaendonck and M.~Vonk,
\emph{Painlev\'e~I and exact WKB: Stokes phenomenon for two-parameter transseries},
J. Phys. A \textbf{55} (2022), 454003; arXiv:2204.09062.

\bibitem{wang-zhong}
R.-H.~Wang and M.~X.~X.~Zhong,
\emph{Pattern-avoiding permutations and differential transcendence},
arXiv:2612.26140 (2026).

\bibitem{zwegers}
S.~P.~Zwegers,
\emph{Mock Theta Functions},
Ph.D.\ thesis, Universiteit Utrecht, 2002; arXiv:0807.4834.

\end{thebibliography}
\end{document}